\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=157mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr}
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={One contracting word and critical Hausdorff gauges},pdfauthor={Axel Hu (sponsor)},pdfsubject={Random matrix products, affine series and flags}}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\fancypagestyle{main}{%
\fancyhf{}\fancyhead[L]{\small\sffamily\color{ink}One contracting word and critical Hausdorff gauges}%
\fancyhead[R]{\small\sffamily\color{ink}\thepage}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries\color{ink}#1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    29 December 2026\par}
  \vskip 3pt
  {\small\sffamily\color{ink}Research, writing and Lean formalization by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}

\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\HH}{\mathcal H}

\newcommand{\cM}{\mathcal M}
\newcommand{\ve}{\mathbf e}
\newcommand{\eps}{\varepsilon}
\newcommand{\law}{\operatorname{law}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\stout}{\href{https://doi.org/10.1214/aoms/1177696721}{doi:10.1214/aoms/1177696721}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cV}{\mathcal V}
\newcommand{\cD}{\mathcal D}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rad}{\operatorname{spr}}

\newcommand{\code}[1]{\texttt{\small #1}}

\numberwithin{equation}{section}
\newcommand{\suppfile}[2]{\href{https://github.com/AxelHu/lean-formalizations/blob/d71fd038a8018d42dad7ba4fca2e4c472f2e9014/critical-gauges/#1}{#2}}
\begin{document}
\paperhead{One contracting word\\and critical Hausdorff gauges}

\begin{abstract}
For i.i.d. invertible matrices with a second logarithmic
moment and zero top exponent, the product has arbitrarily
small norm along almost every path if and only if one word
in the support has norm less than one. We compute both
extremes at the iterated logarithm scale, including ties and
nonsplit extensions. With an exponential moment the two constants
also govern moderate deviations and the one-sided quadratic
terms of the pressure. A determinant test describes failure
of the word criterion.

For affine measures at the entropy threshold the test compares
one cylinder's singular value function with its probability.
It gives a common null carrier at a larger Hausdorff gauge,
also for conditional laws after revealing marks.
We quantify the entropy lost to exact overlaps and give
a sharp bound from one pair of colliding words.
A separate finite-alphabet proof formalized in Lean
treats every real dimension $0<s\le d$. Applications include limiting flags
and a Cantor set in three-space whose distance law from
every centre is singular and gives full mass to the interior
of its support.
\end{abstract}

\newcommand{\routehead}[1]{\par\addvspace{5pt}%
 \noindent{\small\sffamily\bfseries\color{ink}#1}\par\nobreak}
\begingroup
\fontsize{9.5}{10.9}\selectfont
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0.6em}{2em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\addtocontents{toc}{\protect\routehead{The test and its consequences}}
\section{A test at zero growth}\label{words}

Let $G_n=A_n\cdots A_1$ be a product of independent,
identically distributed invertible real matrices.
Suppose $n^{-1}\log\|G_n\|\to0$ almost surely. A word
$A_k\cdots A_1$ of norm less than one can be repeated to
give arbitrarily small norms. On a typical path, however,
a long run of copies has to undo all the expansion built up
before the run. Even the sign of the typical fluctuation
can depend on which subspaces have the largest growth rate.

Here and below logs are binary except for $\ln$. Put
\[
 L(t)=\sqrt{2t\ln\ln t}\quad(t>e),\qquad
 \mathfrak m(g)=\log\max(\|g\|,\|g^{-1}\|).
\]
All spaces on which matrices act have positive finite dimension.
Use Euclidean operator norms unless otherwise stated. A word is
a nonempty finite sequence of elements of the topological
support. Strict inequalities on a word are thus witnessed with
positive probability at its length.

\begin{thm}[One contracting word]\label{one}
Assume $\E \mathfrak m(A_1)^2<\infty$ and zero top exponent.
There is a constant $\kappa\ge0$ such that almost surely
\[
       \liminf_{n\to\infty}\frac{\log\|G_n\|}{L(n)}=-\kappa .
\]
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\kappa>0$.
\item Almost surely $\liminf_n\|G_n\|=0$.
\item There is a word of norm less than one.
\item There is a word of spectral radius less than one.
\end{enumerate}
\end{thm}

In the last two conditions we may use different lengths.
The equivalence of those two follows immediately by taking
powers. In particular the test is independent of the norm.
The length of the witness is unrestricted. For a finite
alphabet, Section~\ref{struct} reduces the alternative to
linear feasibility with one equation for each letter.

We shall need a simultaneous version. A letter $g$ now
consists of a tuple of matrices $g_j\in\GL(V_j)$,
$1\le j\le J$. Multiplication is coordinatewise. Let
$\cA\subset[0,\infty)^J$ be finite and nonempty, and put
\begin{equation}\label{cost}
 F(g)=\max_{a\in\cA}\sum_j a_j\log\|g_j\|,\qquad
 \overline F=\max_{a\in\cA}\sum_j a_j\lambda_j .
\end{equation}
Here $\lambda_j$ is the top exponent in the $j$th space,
and $G_n$ denotes the tuple product. A real sum over the
letters can be added to any branch by including a positive
one-dimensional representation. Dependence between entries
of a tuple is unrestricted.

\begin{thm}[Simultaneous test]\label{joint}
Assume $\E\max_j \mathfrak m(g_j)^2<\infty$ and $\overline F=0$.
Then
\begin{equation}\label{liminf}
 \liminf_n F(G_n)/L(n)=-\kappa \qquad\text{almost surely}
\end{equation}
for a deterministic $\kappa\ge0$ given in
\eqref{constant}. It is positive if and only if
$F(g)<0$ for a word product $g$. If it vanishes, $F(g)\ge0$
for every word. The assertions hold for either order of
multiplication, with the same constant.
\end{thm}

For the reverse order, transpose each letter. Transposition
preserves singular values and reverses products. In particular
it preserves the set of possible costs at each length and
their distributions. The almost sure statements follow by
applying the proof to the transposed law. We check the
constant at the end of Section~\ref{tri}.
Any choice of equivalent norms affects \eqref{liminf} by
$o(1)$ after division by $L(n)$.

There is also a simultaneous spectral test. Write $F_{\rm sp}$
for \eqref{cost} with spectral radii in place of norms.
Then $F_{\rm sp}(g)\le F(g)$ and
\[
           \lim_{m\to\infty} \frac{F(g^m)}m=F_{\rm sp}(g)
\]
by the spectral radius formula in each complexified space
and finiteness of the maximum. Thus a strict spectral
inequality for one word gives a strict norm inequality
for all sufficiently high powers of that same word.
In the other direction the word itself works.

\begin{cor}[Repeated strict crossings]\label{cross}
Under the moment assumption of Theorem~\ref{joint}, with
no restriction on $\overline F$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item With positive probability $F(G_n)<0$ infinitely often.
\item $\overline F\le0$ and some word satisfies $F_{\rm sp}(g)<0$.
\item There exists $\eta>0$ such that almost surely
$\liminf_n F(G_n)/L(n)\le-\eta$.
\end{enumerate}
In particular, for one matrix action, repeated visits
to the open unit ball with positive probability imply
arbitrarily small norms almost surely.
\end{cor}
\begin{proof}
Almost surely $F(G_n)/n\to\overline F$. Thus (i) rules
out positive drift and supplies a strict word, giving (ii).
If the drift is negative then $F(G_n)/L(n)\to-\infty$.
At zero drift use the common power above and
Theorem~\ref{joint}. This proves (iii), which implies (i).
\end{proof}

Strictness matters, as the identity shows. One visit is
also insufficient. Equiprobable scalars $1/2$ and $4$
give a strict visit with probability $1/2$ at time one
and have positive drift.

\subsection{What the test measures}

A single word must improve all the costs at once. For instance,
let $X$ be a fair sign and take the diagonal entries $2^X,2^{-X}$.
Each coordinate separately has a negative excursion. The norm
of the product is at least one at every time. The same obstruction
can occur for an irreducible group which permutes a finite
collection of subspaces. At the opposite extreme, an upper
triangular system can have no contracting letter, a nontrivial
extension between equal exponents and a contracting word.
Section~\ref{examples} gives examples of both effects.

For one strongly irreducible action with unbounded projective
image, the nondegenerate iterated logarithm law is contained
in the work of Benoist and Quint
\cite[Theorem~1.1, Remarks~1.2 and \S4]{BQ}. Their treatment
of simultaneous actions, in particular Theorem~4.11, is also
a starting point for our argument. For a simple top exponent
and an exponential moment, Barrientos and Malicet
\cite[Theorem~D]{BM} obtain, among other results, a strong
approximation for the log norm without irreducibility.
Our concern here is with
competition between invariant pieces, including off-diagonal
entries and nonintegral powers. Descending to irreducible
quotients alone gives one inequality for the norm. To get
the other at the right times we control every moving
subinterval of the product. A single extremal direction in
a finite-dimensional space of martingale differences then
makes all the long subintervals behave as needed.

Section~\ref{affine-test} translates the result into a
Hausdorff gauge. Sections~\ref{return}--\ref{tri} prove
Theorem~\ref{joint}. Section~\ref{pressure} treats the
opposite extreme and the two pressure coefficients.
Section~\ref{struct} gives a criterion on the original
representation.

A reader interested in a finite alphabet and the sign of
the gain can start with Section~\ref{change}, referring back
to the geometry in Sections~\ref{si-start} and \ref{nets}.
Sections~\ref{change}--\ref{observed} give a direct proof
by replacing random blocks with a single prescribed word.
The earlier Sections~\ref{si-start}--\ref{nets} give an
alternative test at integer dimensions. The last part treats
flags, exact overlaps and distance laws. The singularity
results are independent of any formula for Hausdorff dimension.

\section{Affine laws at a real dimension}\label{affine-test}

\subsection{The cost of a word}

Let $(g_i,M_i)$ be independent copies of a pair on standard
Borel spaces. A letter specifies an affine map
$f_i(x)=A_i x+b_i$ of $\R^d$, with $A_i$ invertible.
The mark $M_i$ is revealed. Given $M=m$ the remaining label
has a countably supported law with masses $p_m(g)$ for almost
every $m$. We take measurable versions, put
\[
 I_i=-\log p_{M_i}(g_i),\quad h=\E I_i,\quad
 S_n=\sum_{i\le n}I_i,\quad \cM=(M_i)_{i\ge1},
 \qquad G_n=A_1\cdots A_n,
\]
and assume
\begin{equation}\label{assume}
             \E(I_1^2+\mathfrak m(A_1)^2)<\infty .
\end{equation}
Conditional atom masses can be evaluated
by integrating the indicator of the diagonal. Constant marks
give the usual case. The labels may distinguish coincident
maps. Aggregating them when possible can improve the test.

Let $0<s\le d$, $q=\lceil s\rceil$ and $u=s-q+1$.
Use decreasing singular values and write
\[
  \varphi^s(G)=\prod_{j<q}\sigma_j(G)\ \sigma_q(G)^u
   =\|\wedge^{q-1}G\|^{1-u}\|\wedge^q G\|^u,
\]
with the zeroth exterior power acting by one.
With $\lambda_1\ge\cdots\ge\lambda_d$ the Lyapunov
exponents in the original space put
\begin{equation}\label{affinerate}
       \gamma_s=h+\sum_{j<q}\lambda_j+u\lambda_q .
\end{equation}
The exponents may repeat. At $\gamma_s=0$ consider the test
\begin{equation}\label{saving}
          \pr\{\varphi^s(G_k)<2^{-S_k}\}>0
                     \quad\text{for some } k\ge1 .
\end{equation}
In a finite unmarked alphabet this asks for one cylinder
whose $s$-cost falls below its probability.
Theorem~\ref{affine-exception} below characterizes failure
of this test by a product of powers of determinants on
the irreducible factors of the original action.

\begin{thm}[A common carrier]\label{generalcarrier}
For constant marks let $\mu$ be any probability satisfying
$\mu=\E(f_1)_*\mu$. If $\gamma_s<0$, or if $\gamma_s=0$
and \eqref{saving} holds, then $\mu$ is carried by a
countable union of compact sets of zero $s$-dimensional
Hausdorff measure. In fact we can use the larger gauge
\begin{equation}\label{psi}
  \psi_{s,c}(r)=r^s\,2^{cL(\log(1/r))}
\end{equation}
near zero, extended monotonically. At equality with $\lambda_q<0$ take
$0<c<\kappa/\sqrt{-\lambda_q}$, where $\kappa$ is from
Theorem~\ref{joint} for $\log\varphi^s(G_n)+S_n$.
If $\lambda_q=0$ or if $\gamma_s<0$, every $c>0$ works.

For general marks suppose the output is the affine series
$Y=\lim_n f_1\cdots f_n(0)$, for example when
$\lambda_1<0$ and $\E\log(1+\|b_1\|)<\infty$.
Then the conclusion applies to
$\law(Y\mid\cM)$ for almost every environment.
In fact it applies to the stationary extension described below
with $Y_0$ in place of $Y$. There is a single measurable
set of full joint probability whose section at every mark
sequence is a countable union of compact gauge-null sets.
\end{thm}

\noindent
A precise way to include both assertions is to extend an
arbitrary stationary law by past choices of letters. In the
presence of marks we always assert the conclusion for the
conditional law in this extension. Averaging different null
carriers over a nonatomic environment need not give a singular
measure.

\begin{proof}
For a stationary law, take a terminal $Y_N$ of law $\mu$
independent of the first $N$ letters and work backwards by
$Y_{i-1}=f_i(Y_i)$. These finite-dimensional laws are
consistent by stationarity. In the resulting process each
$Y_n$ has law $\mu$ and is independent of the prefix through
$n$. For a convergent affine series take the actual tail
series. It has these same properties. The displayed sufficient
conditions give convergence by exponential decay of the
products and subexponential growth of $\|b_i\|$.

Write $v=-\lambda_q\ge0$, using \eqref{affinerate} and
$h\ge0$. In the critical case apply Theorem~\ref{joint}
to the two exterior powers and the scalar $2^{I_i}$.
Choose $\eta>0$ and $b$ with
\[
                    c\sqrt{v+\eta}<b<\kappa .
\]
Almost surely infinitely many prefixes satisfy
\begin{equation}\label{cheap}
 \log\varphi^s(G_n)+S_n<-bL(n),\qquad
      -\log\sigma_q(G_n)\le(v+\eta)n .
\end{equation}
In the strict case the strong law for the exponents gives
the same conclusion for any fixed $b>c\sqrt{v+\eta}$.
These tests see only the prefix. At the successive times
passing them, the chance of $\|Y_n\|>K$ equals
$\mu\{\|x\|>K\}$, by summing over each possible stopping
time. The probability of failure eventually at all such
times is at most this number by Fatou's lemma. Letting $K$ increase, almost surely some integer $K\ge1$
works infinitely often.

Fix versions of the conditional letter kernels everywhere.
For arbitrary marks and $K$, each successful prefix
with positive conditional mass $2^{-S_n}$ contributes the affine
image of a ball of radius $K$. At scale $r_n=\sigma_q(G_n)$
this ellipsoid is covered by at most
\[
       C_{d,K}\prod_{j<q}\frac{\sigma_j(G_n)}{r_n}
       =C_{d,K}r_n^{-s}\varphi^s(G_n)
\]
balls of diameter at most $r_n$, by subdividing an enclosing
box. The estimate $r_n^s\le\varphi^s(G_n)<2^{-bL(n)}$
forces the diameters uniformly to zero. Summing their gauge
cost at length $n$ gives at most
\[
 C_{d,K}\, 2^{-bL(n)+cL((v+\eta)n)}
      \sum_{\rm prefixes}2^{-S_n}.
\]
The sum is at most one. The resulting costs are summable.
For each sequence of marks the limsup has zero gauge
measure, hence so does the union over $K$. This is a
measurable set of pairs of marks and points. At level $n$,
integrate the indicator that the word succeeds, has positive
conditional mass and its image of the closed ball contains
the point, against the product of the conditional letter
kernels. Positivity of this integral tests membership in
the union of images. The indicator is measurable, using
the inverse affine map for the last condition. No enumeration
of the atoms is necessary.

This set has full joint mass by the preceding argument.
Choose a compatible Polish realization of the mark space
and take countably many compact subsets of the set of
pairs whose union still has full mass. Their sections
are compact and gauge-null for every sequence. Disintegration
gives the conditional probability assertion.
\end{proof}

\subsection{Observations}

The carrier can be fixed before choosing any locally Lipschitz
map. Its image has zero $\HH^s$ measure for every such map,
by using compact pieces. More generally a map which is
$\alpha$-H\"older on countably many pieces covering a set
of full measure has image law singular with respect to
$\HH^{s/\alpha}$, provided the map is measurable.
For $s=1$ this includes the distance from each prescribed
centre. The law being singular says nothing by itself
about the length of the whole distance set.
Section~\ref{dust} gives an example with intervals.

Failure of \eqref{saving} only rules out this particular
gain at prefixes. Take two similarities of ratio $1/2$
and equal weights on the line. The two half intervals in
$[0,1]$ give length measure. If the two labelled maps
coincide the law is an atom. The costs and labelled
probabilities in these examples are identical.

\section{A witness of length three and two obstructions}\label{examples}

\subsection{An extension with equal exponents}

Choose independent fair signs $X,Y$ at each step and write
\[
       B=\begin{pmatrix}2^X&2\\0&2^Y\end{pmatrix},
       \qquad A=4^{-1/s}B,\qquad s=8/7 .
\]
Give the four letters weight $1/4$ each. The off-diagonal
entry makes the two diagonal coordinates interact. In
particular the letter with $X=Y=-1$ has a nontrivial Jordan
block. All $A$ are strict contractions, since
$4^{-1/s}(1+\sqrt5)<1$. Indeed, for a matrix with nonnegative
entries the Euclidean operator norm increases weakly with
each entry. Both exponents of the $B$-product are zero,
by the triangular form. Thus $\gamma_s=0$.

Dividing the cylinder cost by its mass gives exactly
$\varphi^s(B_w)$. Among words of length $n$ the minimum
is attained by repeating $X=Y=-1$. Both the operator norm
and absolute determinant are minimized there, and
$\varphi^s(G)=\|G\|^{2-s}|\det G|^{s-1}$. At this word
\[
 B_w=2^{-n}\begin{pmatrix}1&4n\\0&1\end{pmatrix},\qquad
 \varphi^s(B_w)=2^{-sn}\big(2n+\sqrt{4n^2+1}\big)^{2-s}.
\]
The last expression exceeds one at lengths one and two,
and is less than one at length three. Indeed one compares
$(2n+\sqrt{4n^2+1})^3$ with $2^{4n}$, using
$2n+\sqrt{4n^2+1}>4n$ for the first two comparisons
and $6+\sqrt{37}<13$ for the third.

The active linear forms in the calculation \eqref{constant}
are $X+(s-1)Y$ and $(s-1)X+Y$. Their segment is closest to
zero at its midpoint, so $\kappa=s/\sqrt2$. In particular
for every choice of translations the series law is carried
by a set of zero $\HH^{\psi_{s,c}}$ measure for
$0<c<s^{3/2}/2$. The size of the off-diagonal entry matters
to the witness but does not enter this fluctuation constant.
If that entry is independently given either sign, and the
normalization is changed to $8^{-1/s}$ for the eight labels,
two consecutive small diagonal letters with opposite signs
already give a scalar product matrix of norm $1/4$.
See \suppfile{checks/witness.py}{\texttt{witness.py}} for
the exact finite checks.

\subsection{Opposite fluctuations}

Set $Y=-X$ and give the upper entry either sign independently
with equal probabilities, keeping four labels. The determinant
of every $B$ is one. The exponents are still zero but
$\varphi^s(B_w)\ge1$ for every word. The active diagonal
fluctuations cancel in their convex hull.

Irreducibility alone does not prevent the same phenomenon.
Let $D=\diag(2,1/2)$ and let $R$ be a quarter-turn. Choose
$D^X R^J$ with $X$ a fair sign and $J$ an independent fair
bit. The generated group contains $D$ and $R$, so has
no common invariant line. It preserves the pair of axes.
Each product has norm $2^{|S|}$, where, conditional on the
bits, $S$ is a sum of independent fair signs. In particular
the top exponent is zero by the exponential tail bound for
that sum and Borel--Cantelli. No word has norm less than one.
At $s=1$ scaling each matrix by its probability again gives
strictly contracting affine linear parts at the threshold.

\addtocontents{toc}{\protect\routehead{Fluctuations of matrix products}}
\section{Returning to strongly irreducible quotients}\label{return}

\subsection{A finite quotient of the letter group}

We prove Theorem~\ref{joint} for products acting on the
left, so that a new letter multiplies on the left.
Let $\Gamma$ be the closed group generated by the support in
$\prod_j\GL(V_j)$. For each $V_j$ choose a flag of invariant
subspaces, allowing the two trivial endpoints. We allow
invariance under a common closed normal subgroup $H$ of
finite index in $\Gamma$. Maximize the sum of the lengths of
these flags over all such choices of flags and $H$. This
integer is bounded by the sum of the dimensions.

On every successive quotient the action of $H$ is strongly
irreducible. Here this means that there is no invariant
finite union of proper linear subspaces containing a nonzero
vector. In fact a finite union as above would give a finite
orbit of nonzero proper subspaces, by looking at components
of maximal dimension. We use that a real vector space cannot
be covered by finitely many proper subspaces. The stabilizer
of such a component is closed and of finite index in $H$.
Its core in $\Gamma$ is still closed and of finite index.
Passing to the core allows insertion of another member in a
flag, a contradiction.

Return to the identity of the finite quotient $\Gamma/H$.
This quotient is discrete since $H$ is also open. The positive
words visit every state of the quotient, so the first return
time $\tau$ has an exponential tail. The successive return
products form an independent sequence with common law $\nu$.
Their log norm bounds are in $L^2$. Indeed for the envelope
$M_i=\max_j \mathfrak m(g_{i,j})$ we have
\[
       \left\|\sum_{i=1}^{\tau} M_i\right\|_2
       \le\|M_1\|_2\sum_{i\ge1}\pr(\tau\ge i)^{1/2},
\]
since the event uses only the earlier letters. The same
argument works for any moment of order at least one.

The support of $\nu$ generates a dense subgroup of $H$.
Every first return word in the support of the original law
has product in $\supp\nu$, by openness of the cosets and
continuity. Hence the group generated contains all positive
loops. To see the density, choose a positive path $t_q$ to
each quotient state $q$, using the empty word at the identity.
With a transition $q\mapsto aq$, the element
$t_{aq}^{-1}a t_q$ is a quotient of two positive loops,
by prepending on the left a common positive product that
brings $aq$ back to the identity. The inverse transitions
give the inverse of such elements. Telescoping along paths
shows that the generated group contains the intersection
of $H$ with the group of signed words, which is dense in
$H$. An invertible semigroup preserving a finite union as
above permutes its components of largest dimension.
Consequently every diagonal quotient is strongly irreducible
also for the positive return semigroup.

A word with $F(g)<0$ can be repeated to a loop. It remains
strict by subadditivity, and splits into first return words.
This is the only place where we need to change the witness
to fit a finite quotient.

\subsection{The diagonal processes}

Use orthogonal splittings of the flags. The $j$th return
matrix is block upper triangular. Index its diagonal blocks
by $b\in\cB_j$ and call the corresponding action
$D_{jb}$. Let $\ell_{jb}$ be the top exponent of this
action per return and $\Lambda_j=\max_b\ell_{jb}$.
We shall see directly that
$\Lambda_j=(\E\tau)\lambda_j$.

We describe one of the actions, writing it as $D$.
By \cite[Lemma~4.13]{BQ}, on a subquotient of an exterior
power there is a strongly irreducible proximal action $P$
and an integer $r\ge1$ such that for all return products $g$
\begin{equation}\label{proxrep}
       \big|\log\|P(g)\|-r\log\|D(g)\|\big|\le C .
\end{equation}
The action on the subquotient is continuous and its positive
and negative log norm bounds have finite second moments.
Here and later one-dimensional actions may simply be treated
as additive logs of absolute values.

Write the return variables as $g_i'$ on a two-sided product
space. In the proximal action take the stationary line $x_i$
determined by the past through $i$, with
$x_i=P(g_i')x_{i-1}$ in projective notation
\cite[Remark~4.10]{BQ}. Write
\[
    \sigma(B,x)=\log(\|Bv\|/\|v\|),\qquad x=\R v .
\]
By \cite[Proposition~4.9]{BQ} there is a bounded continuous
function $h_D$ such that
\begin{equation}\label{mart}
 Z_{D,i}=\frac{\sigma(P(g_i'),x_{i-1})+
                   h_D(x_i)-h_D(x_{i-1})}{r}-\ell_D
\end{equation}
has conditional mean zero given the strict past. The
constant follows from \eqref{proxrep}, or by averaging
the cocycle in its stationary distribution. All coordinates
use the same past. They are jointly stationary ergodic
square-integrable martingale differences.
We denote the variable at time one by $Z_D$ and use
$T_n(Z_D)=\sum_{i=1}^n Z_{D,i}$, with $T_0=0$. This notation
extends linearly to their real span.

\section{An estimate for every subinterval}\label{moving}

Fix a proximal action from \eqref{proxrep}, and write
$B_{i,j}=P(g_j'\cdots g_{i+1}')$ for $0\le i<j$.
We shall need intervals chosen after the entire walk has
been seen. Controlling one interval at a time by a bound
in probability would leave a large counting loss.

\begin{lem}\label{lag}
Let
\[
   D_i^*=\sup_{j>i}\{\log\|B_{i,j}\|-\sigma(B_{i,j},x_i)\}.
\]
For any $p>0$ for which the log condition number of one
step of this proximal action is in $L^p$, one has
$D_i^*\in L^p$ and almost surely
\[
                     \max_{0\le i<n}D_i^*=o(n^{1/p}).
\]
\end{lem}

\begin{proof}
Take a stationary projective covector for the transposed
walk, with law $\nu^*$. This action is also strongly
irreducible and proximal. Use unit representatives in
absolute pairings. There is a $\delta>0$ such that for
every unit vector $v$
\[
          \nu^*\{f:|f(v)|\ge\delta\}\ge1/2 .
\]
This follows by compactness and zero mass on each fixed
projective hyperplane. The assertion in dimension one is
immediate.

Fix a terminal time $N>i$. Starting with an independent
$f_N$ of law $\nu^*$, propagate covectors backwards using
the transposes. For each $j$ the resulting $f_j$ has law
$\nu^*$ and is independent of the walk through time $j$.
Stop at the first $j\le N$ where the displayed loss in
the lemma exceeds $t$. At this time a leading left singular
vector $v$ of $B_{i,j}$ can be chosen using the past
through $j$. On $|f_j(v)|\ge\delta$ we have
$\|B_{i,j}^{\mathsf T}f_j\|\ge\delta\|B_{i,j}\|$.
Consequently
\[
       |f_i(x_i)|=
       \frac{|f_j(B_{i,j}x_i)|}{\|B_{i,j}^{\mathsf T}f_j\|}
          \le 2^{-t}/\delta .
\]
Summing over the first hitting times, and then increasing
$N$, gives
\begin{equation}\label{dual-tail}
 \pr\{D_i^*>t\}\le
   2(\nu^*\otimes\nu_+)\{(f,x):|f(x)|\le2^{-t}/\delta\},
\end{equation}
where $\nu_+$ is the stationary law of $x_i$. In
particular the two variables on the right are independent.
We used independence at the \emph{terminal} time and the
unconditional pair at $i$, without conditioning this pair
on the hitting event.

P\'eneau's log regularity theorem
\cite[Corollary~1.5, (9)]{Peneau} gives a finite
$p$th moment of $|\log|f(x)||$ for this pair. Indeed
distance from a projective hyperplane in the angular
metric is $|f(x)|$ up to constant factors. This proves the
first claim. Stationarity and summability of
$\pr\{(D_i^*)^p>\eps i\}$ over positive $i$ prove the
second by Borel--Cantelli.
\end{proof}

\begin{cor}\label{simul}
For every diagonal block, simultaneously almost surely,
\[
 \max_{0\le i<j\le n}
 \big|\log\|D(g_j'\cdots g_{i+1}')\|-(j-i)\ell_D
              -T_j(Z_D)+T_i(Z_D)\big|=o(\sqrt n).
\]
\end{cor}
\begin{proof}
Apply Lemma~\ref{lag} with $p=2$, then
\eqref{proxrep} and the telescoping correction in
\eqref{mart}. There are only finitely many blocks.
\end{proof}

\subsection{A second proof at the scale needed here}

For the iterated logarithm law one may also use
\cite[Proposition~4.5]{BQ} in \eqref{dual-tail}.
This gives $\E D_i^*<\infty$ under a second logarithmic
moment. Take $m=2^k$ and consider all starts through
$m^2$. At the multiples of $m$ the largest $D_i^*$ is
$o(m)$ almost surely, since
$\sum_k (2^k+1)\pr\{D_0^*>\eps 2^k\}<\infty$.
For any intermediate start $i$ and the next grid point $l$,
\[
       D_i^*\le D_l^*+\sum_{h=i+1}^{l}
                \log(\|P(g_h')\|\|P(g_h')^{-1}\|).
\]
This covers end times before $l$ as well. Each sum on the
right is $o(L(m^2))$ uniformly. To see this, truncate the
nonnegative summands at $K$. The truncated part costs
at most $Km$. The expectation of the excess costs $O(m)$.
For the centered excess, the scalar iterated logarithm law
bounds the limsup of the maximum interval sum divided by
$L(m^2)$ by twice its standard deviation. Let $K$ tend to
infinity. Interpolation between successive squares $4^k$
gives the preceding corollary with $o(L(n))$ in place of
$o(\sqrt n)$. This weaker bound suffices throughout the
proof of Theorem~\ref{joint}.

\section{Which fluctuations can vanish?}\label{margins}

\subsection{Restricting a martingale identity to a word}

The next observation transfers linear identities between
random variables to spectral radii. We need no simplicity
of the eigenvalue of largest modulus for the word being
tested. Write $\rad$ for spectral radius.

\begin{lem}\label{period-test}
If $\sum_D c_D Z_D=0$ in $L^2$, then for any product
$w$ of $l$ letters in $\supp\nu$,
\[
          \sum_D c_D\big(\log\rad(D(w))-l\ell_D\big)=0 .
\]
\end{lem}
\begin{proof}
The identity for the corrected increments \eqref{mart}
holds on the product of the joint stationary support of
the lines and $\supp\nu$. Indeed it holds almost surely
there by independence, and the functions are continuous.
The joint stationary support is forward invariant for
every such letter, by stationarity and continuity.
We may therefore iterate the identity on $w^m$.

Choose a tuple of lines in this support whose component
in each proximal representation has a nonzero projection
onto the sum of generalized eigenspaces of $P(w)$ with
maximal eigenvalue modulus. This is possible since the
excluded sets are finitely many proper projective
subspaces in the respective coordinates, each of marginal
measure zero. For such a line $x$,
\[
             \lim_m m^{-1}\sigma(P(w)^m,x)=\log\rad(P(w)).
\]
This follows from Jordan form, allowing a polynomial loss
both for the power and for its inverse on the leading
space. The correction terms are bounded. In
\eqref{proxrep} take the same powers to see that
$\log\rad(P(w))=r\log\rad(D(w))$. Dividing the iterated
identity by $m$ proves the result.
\end{proof}

\subsection{The constant at a tie}

For a return product of length $n$, the norm in coordinate
$j$ is at least the norm of each diagonal block. Conversely
each block entry of the product is a sum of products
indexed by monotone paths through $\cB_j$. Each path
has at most $|\cB_j|-1$ transitions between different
blocks, and consequently there are only polynomially many
paths. The norm of a transition is bounded by the norm
of that return matrix. The largest log norm envelope of
any individual return among the first $n$ is almost surely
$o(\sqrt n)$ by the second moment. Between transitions
we have diagonal subintervals. By Corollary~\ref{simul}
and the ergodic theorem the log norm on each such
subinterval of length $m$ is $m\ell_{jb}+o(n)$,
uniformly in its endpoints. Hence the top rate per return
is $\Lambda_j$. Evaluating the original product at these
same times gives $\Lambda_j=(\E\tau)\lambda_j$.

Let $\cA_0$ consist of the $a\in\cA$ with
$\sum_j a_j\Lambda_j=0$, and let $\cB_j^0$ consist of the
blocks with $\ell_{jb}=\Lambda_j$. These sets are nonempty.
In the real Hilbert space spanned by the martingale
differences, form the following finite set and constants
\begin{align}
 \cV&=\left\{\sum_j a_j Z_{j b_j}:
                a\in\cA_0,\ b_j\in\cB_j^0\right\},\notag\\
 k_*&=\dist(0,\conv\cV),\qquad
                 \kappa=k_*/\sqrt{\E\tau}.                 \label{constant}
\end{align}
The norm used for this distance is the $L^2$ norm of
one increment. In particular correlations between the
coordinates of a letter are retained.

\begin{prop}\label{positive}
A word with strictly negative cost implies $k_*>0$.
\end{prop}
\begin{proof}
Take a strictly negative loop as in Section~\ref{return}.
If zero belonged to the convex hull, its convex combination
would be a linear identity to which Lemma~\ref{period-test}
applies. The drift terms vanish separately for each
active choice. On the other hand, for every such choice,
\[
       \sum_j a_j\log\rad(D_{jb_j}(w))
         \le\sum_j a_j\log\|w_j\|\le F(w)<0 .
\]
The first inequality uses invariance of the flags
and nonnegative coefficients. The convex combination
cannot be zero.
\end{proof}

It is essential here that the choice of a diagonal block
be made separately for each coordinate. Even when the
underlying random letters are the same, the fastest
subspaces of the different matrices need not be related.

\section{The shape of a deep excursion}\label{lines}

At a time when one linear combination reaches its extremal
fluctuation we will need the shape of all the other paths.
For clarity we give the precise consequence of the
martingale iterated logarithm law that we use.

\begin{lem}\label{line}
Let $\cD$ be a finite-dimensional real space of
square-integrable martingale differences over one ergodic
measure-preserving shift and a common shifted filtration.
Give it the $L^2$ inner product. Write $T_n(V)$ for partial
sums, as in Section~\ref{return}. For fixed $U\ne0$ in
$\cD$ there are almost surely times $n\to\infty$ with
$T_n(U)/L(n)\to\|U\|_2$. Along \emph{every} such sequence,
for all $V\in\cD$,
\begin{equation}\label{straight}
  \sup_{0\le t\le1}
  \left|\frac{T_{\lfloor nt\rfloor}(V)}{L(n)}
           - t\frac{\ip{V}{U}}{\|U\|_2}\right|\longrightarrow0 .
\end{equation}
\end{lem}

\begin{proof}
Stout's scalar theorem \cite{Stout} gives the times of
attainment. We establish just the upper estimates required
to identify these paths. For any fixed $A,B$ and rational
$t\in[0,1]$, put $m=\lfloor nt\rfloor$. Then almost surely
\begin{equation}\label{twopiece}
 \limsup_n \frac{T_m(A)+T_n(B)-T_m(B)}{L(n)}
       \le\big(t\|A\|_2^2+(1-t)\|B\|_2^2\big)^{1/2}.
\end{equation}
Moreover each of the scaled paths in \eqref{straight} is
asymptotically equicontinuous, in the sense that the limsup
of its modulus of continuity at $\eta$ tends to zero with
$\eta$.

Here are details. First suppose the increments are bounded.
At times $n=\lfloor\rho^k\rfloor$, $\rho>1$, consider the
martingale sum with increments from $A$ up to $m$ and from
$B$ thereafter. Its predictable sum of conditional variances,
divided by $n$, tends almost surely to the square $v$ of the
right side of \eqref{twopiece}, by the ergodic theorem.
For any $v'>v$ and $b>\sqrt{v'}$ the probability of exceeding
$bL(n)$ while that sum is at most $nv'$ is bounded by
\[
              \exp\{-(b^2/v'+o(1))\ln\ln n\}.
\]
Indeed, for bounded centered increments $X$ and small
$\theta>0$, conditional Taylor expansion bounds the conditional
exponential moment by
$\exp((1+O(\theta))\theta^2\E_{-}X^2/2)$, where $\E_-$
conditions on the preceding sigma field. Compensate by the
sum of these conditional bounds in the exponential
supermartingale and take $\theta=bL(n)/(nv')$.
The displayed probabilities are summable over $k$.
Letting $b$ and $v'$ decrease proves the bound along this mesh.

For a fixed bounded difference, partition $[0,n]$ on the
same mesh of terminal times into consecutive intervals of
length $\lceil\eta n\rceil$, with a possibly shorter last
one. The exponential estimate, stopped at a first crossing
and used with either sign, bounds the maximum displacement
from the left endpoint of each interval eventually by
$C\sqrt\eta\,L(n)$ almost surely. Indeed its conditional
variance budget is at most $2\eta n$ times the squared
increment bound for large $n$, and there are at most
$1+1/\eta$ intervals. The constant $C$ can be chosen
independently of $\eta$ and $\rho$. Two adjacent intervals
control any pair at distance at most $\eta n$.
Taking $\rho=2$ and enclosing each intermediate time in
the next mesh interval gives asymptotic equicontinuity for
all $n$, first for dyadic $\eta$ and then in general.
It also allows passage from the mesh bound in
\eqref{twopiece} to all times by taking a countable
sequence $\rho\downarrow1$. Both cut points move by at
most $(\rho-1)n+O(1)$, and $L$ at consecutive mesh times
has ratio tending to $\sqrt\rho$.

For a square-integrable difference, truncate at level $K$
and subtract the conditional mean of the truncation.
The residual is a stationary ergodic martingale difference
with $L^2$ norm tending to zero. By \cite{Stout}, applied
also to its negative, the limsup of its maximum absolute
partial sum through $n$, divided by $L(n)$, is at most
this norm. This proves both assertions by approximation.

Use \eqref{twopiece} with $A=U+aV$, $B=U$, for both
signs of rational $a$. On times of attainment for $U$,
subtract $\|U\|_2$ from the bound and take the two
one-sided derivatives at $a=0$. This gives the required
value at $t$. It suffices to do this on a basis and for
rational $t$. Equicontinuity gives \eqref{straight}.
\end{proof}

\section{Reassembling the triangular products}\label{tri}

\begin{proof}[Proof of Theorem~\ref{joint}]
Write $W_n=g_n'\cdots g_1'$ for the product at the $n$th
return. Let $V_*$ be the element of least norm in
$\conv\cV$. From the diagonal blocks, Corollary~\ref{simul}
and \eqref{cost}, almost surely
\[
        F(W_n)\ge\max_{V\in\cV}T_n(V)+o(L(n))
                  \ge T_n(V_*)+o(L(n)).
\]
Thus the lower limit on the return clock is at least
$-k_*$ by the scalar iterated logarithm law.

Suppose $k_*>0$. Take the times supplied by Lemma~\ref{line}
with $U=-V_*$. Set
\[
          d_{jb}=-\ip{Z_{jb}}{V_*}/k_*,
       \qquad d_j=\max_{b\in\cB_j^0} d_{jb}.
\]
On every subinterval of length $m$ in the first $n$
returns the $jb$ log norm equals
\[
             m\ell_{jb}+(m/n)L(n)d_{jb}+o(L(n))
\]
uniformly along these times. For large $n$,
$\ell_{jb}+d_{jb}L(n)/n\le \Lambda_j+d_jL(n)/n$
for \emph{all} $b$, since there are only finitely many
strict gaps. In the expansion by monotone paths, replace
each diagonal subinterval by this bound. There are only
boundedly many intervals on a path. The missing times
and all the transition factors contribute at most
$o(L(n))$ to the upper estimate, by the log moment
bound in Section~\ref{margins}. Summing over the polynomial
number of paths adds $O(\log n)$. Therefore, even with
nonsplit extensions,
\[
       \log\|(W_n)_j\|\le n\Lambda_j+d_jL(n)+o(L(n)).
\]
Only active branches can now contribute to the upper
bound at scale $L(n)$. For each $a\in\cA_0$,
\[
 \sum_j a_jd_j
    =\max_{b_j\in\cB_j^0}
       \frac{-\ip{\sum_j a_j Z_{jb_j}}{V_*}}{k_*}
    \le -k_*,
\]
since $\ip{V}{V_*}\ge k_*^2$ for every $V\in\cV$
by minimality on each segment from $V_*$. This proves
attainment of the lower bound. It also produces a strictly
negative word.

If $k_*=0$, Proposition~\ref{positive} gives nonnegativity
on every word. In this case take the same path expansion
with the crude upper bound $m\Lambda_j$ plus the maximum
absolute fluctuation on subintervals. Each
$\max_{l\le n}|T_l(Z_{jb})|/L(n)$ tends to zero in
probability by the $L^2$ martingale maximal inequality.
The simultaneous error remains $o(L(n))$. Hence
$F(W_n)/L(n)\to0$ in probability, and a deterministic
subsequence converges almost surely.

Finally the original time $N_n$ of the $n$th return
satisfies $N_n/n\to\E\tau$. The maximum change of
any coordinate log norm between $N_n$ and $N_{n+1}$
is bounded by the sum of the log envelopes over the
intervening excursion, using also inverse norms.
These sums are identically distributed with finite
second moment, hence $o(\sqrt n)$ almost surely.
The same holds for $F$ up to a fixed factor.
Since $L(N_n)/L(n)\to\sqrt{\E\tau}$, this proves
\eqref{liminf} with \eqref{constant}. Theorem~\ref{one}
is the single-coordinate case.
\end{proof}

\subsection{Why reversing products gives the same constant}

Take the transpose of $H$ and the annihilator flags in
reverse order. The resulting quotients are the transposes
of the old ones. A tuple of first return letters in the
finite quotient, read backwards and transposed, is again
a first return path. Indeed a proper suffix that is a loop
would leave a proper prefix which is a loop. The two return
laws therefore correspond by transposition, including their
lengths. Reversing the order of $n$ independent return
matrices preserves their joint law. Hence at each fixed $n$
the vector of all diagonal log norms has the same law in
the two computations, using dual Euclidean norms.

This vector determines its drift and the Gram matrix in
\eqref{constant}. In fact each centered coordinate through
$n$ returns differs from $T_n(Z_D)$ by a variable bounded
in $L^2$ uniformly in $n$, by Lemma~\ref{lag} at $i=0$.
The covariance matrix divided by $n$ thus tends to the
Gram matrix, by orthogonality across martingale times.
This proves equality of the constants. It does not identify
the times of the excursions for a given realization.

\begin{rem}
The lower limit is intrinsic even though the filtration
of subspaces, the return subgroup and the centering
functions in its calculation may be chosen in several ways.
Off-diagonal entries can affect the fluctuation process.
We have used a straight limiting path only at its lower
extreme. We next determine the upper extreme as well.
\end{rem}

\section{The other extreme, deviations and pressure}\label{pressure}

The set $\cV$ in \eqref{constant} has two quite different
radii. One is the distance to its convex hull. The other is
the length of its longest vector. Both can be read from
the original product, without access to a return clock.
Write $a_0=\E\tau$ and put
\[
     R_*=\max_{V\in\cV}\|V\|_2,\qquad
     c_+=R_*/\sqrt{a_0},\qquad c_-=\kappa .
\]
Write $F_n=F(G_n)$ and, for a sign $e\in\{+1,-1\}$, write
$c_e$ for the corresponding constant.

\begin{thm}\label{two-pressures}
Under the assumptions of Theorem~\ref{joint}, almost surely
\begin{equation}\label{both-ends}
           \limsup_n e F_n/L(n)=c_e .
\end{equation}
Assume in addition that $\max_j\mathfrak m(g_j)$ has an
exponential moment. If $z_n/\sqrt n\to\infty$ and $z_n/n\to0$,
then for each $x>0$
\begin{equation}\label{moderate-both}
 \lim_n\frac n{z_n^2}\ln\pr\{eF_n\ge xz_n\}
               =-\frac{x^2}{2c_e^2},
\end{equation}
where a zero denominator gives $-\infty$.
For $q>0$ sufficiently small the pressure satisfies
\begin{equation}\label{two-curves}
     P_e(q)=\lim_n n^{-1}\ln\E\exp(qeF_n)
              =\tfrac12c_e^2q^2+o(q^2)\qquad(q\downarrow0).
\end{equation}
In fact $\ln\E\exp(qeF_n)/(nq^2)\to c_e^2/2$ jointly
as $q\downarrow0$ and $nq^2\to\infty$.
\end{thm}

In these formulas $F$ still uses binary logs. The outer log
and exponential in the probability and pressure are natural.
For an invertible product under strong irreducibility and
proximality see Xiao, Grama and Liu \cite{XGL} for more
precise moderate deviations for vector growth. Here we
allow ties, arbitrary invariant subspaces and a maximum of
several costs. The two quadratic coefficients can differ,
even when both are positive. For independent fair signs
$X,Y$ use the diagonal letter
$\diag(2^{X+Y},2^{X-Y})$. Its log norm after $n$ steps is
$S_n(X)+|S_n(Y)|$, and the two coefficients $c_-^2,c_+^2$
are $1,2$. Indeed, for every $q>0$,
\[
     P_-(q)=\ln\cosh q,\qquad P_+(q)=2\ln\cosh q.
\]
The factor $\E\exp(-q|S_n(Y)|)$ lies between
$\exp(-q\sqrt n)$ and one by Jensen's inequality. The
factor for the opposite sign lies between $(\cosh q)^n$
and $2(\cosh q)^n$.

In general, if the convex hull contains zero, $F_n\ge0$
on every word and $P_-(q)=0$ by Jensen's inequality and
$\E F_n/n\to0$.

\subsection{Switching between diagonal blocks}

We give a deterministic observation used at both scales.
Let $\mathcal Z$ be the real span of all the $Z_{jb}$
with the $L^2$ norm. We represent a linear functional on
$\mathcal Z$ by a vector in $\mathcal Z$. In particular
the path of partial sums takes values in this space, after
choosing versions on one event of full probability.
For $m$ returns let $S_i$ represent $V\mapsto T_i(V)$.
For a continuous path $h$ starting at zero put
\[
 B(h)=\max_{\substack{0=t_0\le\cdots\le t_D=1\\
                         V_i\in\cV}}
       \sum_{i=1}^D\ip{h(t_i)-h(t_{i-1})}{V_i},
\]
where $D=1+\sum_j|\cB_j|$. We may allow all switches
in this upper bound, even if some are impossible in the
triangular matrices.

Let $b_m\to\infty$, $\ln m=o(b_m)$ and $b_m=o(m)$.
Suppose $S_{\lfloor mt\rfloor}/b_m$ converges uniformly
to $h$ on $[0,1]$, the uniform errors in
Corollary~\ref{simul} are $o(b_m)$, and so are the
largest single return log envelopes. Then
\begin{equation}\label{sandwich-path}
 \max_{V\in\cV}\ip{h(1)}{V}
   \le\liminf_m F(W_m)/b_m
   \le\limsup_m F(W_m)/b_m\le B(h).
\end{equation}
The same assertions hold on subsequences, or for a different
realization at each $m$. The first inequality uses diagonal
blocks. For the last, choose a branch and one term of the
triangular expansion in each coordinate attaining the
largest upper estimate. This costs $O(\log m)$ in total.
Partition at all switches, using submultiplicativity
when an interval is split. Pass to a subsequence with
fixed block choices and convergent interval proportions.
The total linear drift is nonpositive up to the missing
bounded number of times. Unless the branch is active and
each block of positive weight on every interval of positive
limiting length is active, a strictly negative linear term
dominates. Choices of zero weight can always be filled in
by active blocks. Intervals of vanishing proportion have
vanishing scaled fluctuation by uniform convergence.
Dropping the nonpositive losses gives \eqref{sandwich-path}.
In particular the bounds agree on every straight line.

For $b_m=L(m)$ the paths are relatively compact by
Lemma~\ref{line} and its proof, using linear interpolation.
On every limit path, $B(h)\le R_*$. Indeed the proof of
\eqref{twopiece} with any fixed finite rational partition
bounds the corresponding sum by
$(\sum_i(t_i-t_{i-1})\|V_i\|_2^2)^{1/2}$. One uses the
same exponential estimate with $V_i$ on the $i$th piece,
adds their predictable variances, and truncates each of the
finitely many differences as there. A countable intersection
and continuity give all partitions. A longest vector in
$\cV$ attains $R_*$ on the left of \eqref{sandwich-path}
by the scalar law when $R_*>0$. When $R_*=0$ both bounds
vanish. Passing back to original time as in
Section~\ref{tri} proves \eqref{both-ends}.

\subsection{Estimates at intermediate scales}

Here and for the rest of this section assume the exponential
moment. We record the required estimates for martingale
paths, with details to handle dependence between the actions.
Take $b/\sqrt m\to\infty$, $b/m\to0$, write $v=b^2/m$,
and use $Y_m(t)=S_{\lfloor mt\rfloor}/b$, interpolated.
Call a probability negligible if its natural logarithm
divided by $v$ tends to $-\infty$.

Let $X_i$ be the joint projective state of the proximal
actions, and write $\xi_i=S_i-S_{i-1}$.
The state transition is Feller on the compact stationary
support and has a unique stationary law by
\cite[Remark~4.10]{BQ}. The increments are centered given
the preceding state and have uniformly bounded exponential
moments there. In fact the sum of the log envelopes up to
a return has an exponential moment. Sum over possible
lengths, using Cauchy--Schwarz, the exponential tail of
$\tau$ and a sufficiently small exponential parameter.
All the corrections are bounded. The conditional covariance
$Q(X_{i-1})$ is continuous by dominated convergence, and
its stationary average is the identity in our coordinates.
A linear relation used to define the coordinates holds on
the stationary support, by continuity and integration of
its square.

For every fixed $\delta>0$,
\begin{equation}\label{covariance}
 \pr\left\{\max_{j\le m}
   \left\|\sum_{i=1}^j(Q(X_{i-1})-I)\right\|>\delta m\right\}
                                      \le C_\delta e^{-c_\delta m}.
\end{equation}
Indeed the expected block averages converge uniformly
in the starting state. Otherwise a weak limit of the
Ces\`aro averages of transition probabilities from a
sequence of bad states is stationary and contradicts
uniqueness. Choose a fixed block size making each conditional
bias small enough. After subtracting the block conditional
means use the bounded-difference exponential estimate of
Section~\ref{lines} entry by entry. The incomplete block
has bounded cost. This proves \eqref{covariance}.

For a fixed partition and fixed vectors $V_i$ let $J(Y_m)$
be the corresponding sum of increments paired with $V_i$,
and $s^2=\sum_i(t_i-t_{i-1})\|V_i\|_2^2$.
For $x>0$ we have
\begin{equation}\label{mdp-upper}
 \limsup_m v^{-1}\ln\pr\{J(Y_m)\ge x\}
                                  \le-x^2/(2s^2).
\end{equation}
At parameter $\theta b/m$ the conditional log moment
on a step of type $V$ is
\[
    \frac{\theta^2b^2}{2m^2}\ip{Q(X_{i-1})V}V
           +O_\theta((b/m)^3).
\]
This expansion is uniform. Compensate by the conditional
log moments, use \eqref{covariance}, and optimize over
fixed $\theta>0$. Rounding partition times costs
a negligible probability at any fixed positive fraction
of $b$ by the single-step tail. The same estimate stopped
at a first crossing gives, for every $\eta>0$,
\begin{equation}\label{mdp-mod}
 \lim_{\delta\downarrow0}\limsup_m v^{-1}\ln
  \pr\{\sup_{|s-t|\le\delta}\|Y_m(t)-Y_m(s)\|>\eta\}=-\infty .
\end{equation}
Indeed cover by $O(1/\delta)$ overlapping windows of
length at most $3\delta m+3$ and apply the estimate to
both signs of each coordinate with $\theta$ proportional
to $\eta/\delta$, fixed before taking $m\to\infty$.
The same argument bounds the probability that
$\|Y_m\|_\infty>M$ by $\exp(-c M^2v)$ for each large
fixed $M$ and all sufficiently large $m$. These assertions
are immediate in dimension zero.

For a straight line $h(t)=tH$ in $\mathcal Z$ and each
$\eta>0$, we also have
\begin{equation}\label{mdp-lower}
  \liminf_m v^{-1}\ln\pr\{\|Y_m-h\|_\infty<\eta\}
                                \ge-\|H\|_2^2/2 .
\end{equation}
Tilt the conditional law of each next return by
$\exp((b/m)\ip{\xi_i}H)$ divided by its conditional
expectation. The second moment of the full likelihood
ratio is at most $\exp(C_H v)$ by the preceding expansion.
Thus \eqref{covariance} still gives convergence of the
normalized partial sums of covariance errors to zero in
probability under the tilt. The new conditional means are
$(b/m)Q(X_{i-1})H+O_H((b/m)^2)$, with bounded conditional
second moments. The martingale maximal inequality gives
uniform convergence of $Y_m$ to $h$ in tilted probability
since $m/b^2\to0$. The log likelihood divided by $v$
converges to $\|H\|_2^2/2$ in that probability. Restricting
to the event on which it is at most this value plus any
fixed tolerance proves \eqref{mdp-lower}.

\subsection{Application to the product}

Take $m=\lfloor n/a_0\rfloor$ and $b=z_n$.
We detail the errors in using \eqref{sandwich-path} at this
random endpoint. Put $l=\max\{j:N_j\le n\}$, where $N_j$
is the original time of return $j$. For fixed $\delta>0$
the event $|l-m|>\delta m$ has exponentially small probability
in $m$ by the exponential bounds for the independent return
times. An unfinished excursion, or the largest return log
envelope through $2m+1$, costs more than $\eta b$ with
probability at most $C m e^{-c\eta b}$ for fixed $\eta>0$.
This is negligible. So is the same event for the largest
error in Corollary~\ref{simul}. Indeed \eqref{dual-tail}
and Guivarc'h's negative moment estimate
\cite[Remark~4.6, (4.10)]{BQ} give an exponential tail
at each starting point in time. The corrections and
the error in \eqref{proxrep} are bounded.

Consequently for each $\eps>0$ the probability that either
inequality in
\begin{equation}\label{sandwich-prob}
 \max_{V\in\cV}\ip{Y_m(1)}{V}-\eps
                 \le F_n/b\le B(Y_m)+\eps
\end{equation}
fails is negligible. To see the quantifiers, prescribe any
$A>0$ and restrict the path through $2m$ to have scaled
supremum at most a large $M$. Arrange that its oscillations
on windows of length $\delta m$ are at most a sufficiently
small $\eta$. By \eqref{mdp-mod} these restrictions can be
made with exceptional probability at most $\exp(-Av)$.
Use the triangular comparison first at $l$. A branch with
strictly negative drift loses order $m$ and cannot compete
with a diagonal lower bound of order $-O_M(b)$. In an active
branch any inactive block of positive weight used for at
least $\delta m$ times likewise loses order $\delta m$.
On each remaining short piece replace an inactive block
by an active one. Dropping the drift loss and changing the
fluctuation costs at most $O(\eta b)$ on the upper side.
There are boundedly many pieces. Moving the end time from
$l$ to $m$, by clipping or extending the last intervals,
has the same error for the fluctuations. Active drifts
sum to zero at every time. The constants in the errors
depend only on the fixed actions and weights. Choose
$\eta$ small in terms of $\eps$ and then $\delta$ in
terms of $A,M,\eta$. This proves \eqref{sandwich-prob}.

For the negative tail use the lower estimate in
\eqref{sandwich-prob} with the convex combination $V_*$.
For the positive tail round the switch times in $B$ to
a fixed fine mesh. The cost of rounding is arbitrarily small
outside an event of arbitrarily large exponential rate
by \eqref{mdp-mod}. Every resulting sum has $s^2\le R_*^2$
in \eqref{mdp-upper}. Taking the finite union and then
letting the errors decrease gives both upper bounds.
For the matching lower bounds use \eqref{mdp-lower} with
\[
        H=-\frac{x+\eps}{k_*^2}V_*
 \quad\text{or}\quad
        H=\frac{x+\eps}{R_*^2}V,\quad \|V\|_2=R_* ,
\]
respectively, whenever the indicated radius is positive.
On a straight line both functionals in \eqref{sandwich-prob}
equal $\max_{V'\in\cV}\ip H{V'}$. For the first line
use $\ip{V_*}{V'}\ge k_*^2$, with equality for some $V'$.
Both functionals are continuous in the uniform norm.
Taking the errors smaller than the strict margin, then
sending $\eps$ to zero and using $n/m\to a_0$, gives
\eqref{moderate-both}.

\subsection{The two pressures}

Let $Z_n=eF_n$. For every $0<d<1/(2c_e^2)$, with the same
convention at zero, \eqref{moderate-both} gives constants
$B,\delta>0$ such that for all sufficiently large $n$
\[
           \pr\{Z_n\ge y\}\le \exp(-dy^2/n)
               \quad(B\sqrt n\le y\le\delta n).
\]
Otherwise choose a violating sequence with $B\to\infty$
and $\delta\downarrow0$. For $\delta n\le y\le Mn$ retain
the bound at $\delta n$. For $y>Mn$, with $M$ sufficiently
large, the one-letter exponential moment and
$|F_n|\le C\sum_{i\le n}\max_j\mathfrak m((g_i)_j)$ give
an upper bound $\exp(-c y)$. Integrate these bounds against
$q\exp(qy)\,dy$ on the positive half-line. The portion
through $B\sqrt n$ together with the initial one costs at
most $\exp(q B\sqrt n)$. Completing a square bounds the
next portion by $C_d q\sqrt n\exp(nq^2/(4d))$.
The other two portions tend to zero. Thus the joint upper
limit is at most $1/(4d)$.

For $c_e>0$ restrict the expectation to
$Z_n\ge c_e^2nq$ and use \eqref{moderate-both} with
$z_n=nq$. When $c_e=0$ use $Z_n\ge-\eps nq$, whose
probability tends to one by the opposite tail estimate.
This proves the joint limit. For fixed small $q>0$ the
log expectations are subadditive for $e=+1$ and
superadditive for $e=-1$. Fekete's lemma gives finite
limits per letter, using the moment bound and Jensen's
inequality. Taking $n$ arbitrarily large at each small $q$
proves \eqref{two-curves}.

In particular the quadratic term on the negative side is
positive exactly when one strict word exists. If both
terms are equal, the convex hull of $\cV$ is a point by
strict convexity, and the converse holds as well.

\section{A determinant test on the letters}\label{struct}

There is a way to tell when \emph{no} word works, without
a search through products. For a single matrix norm the
answer at zero drift is particularly simple.

\begin{thm}\label{blocknorm}
Under the hypotheses of Theorem~\ref{one}, take any
composition series of the space for the group generated
by the support, with irreducible real factors $W$.
There is no contracting word if and only if there exist
numbers $t_W\ge0$, $\sum_W t_W=1$, such that
\[
           \sum_W\frac{t_W}{\dim W}\log|\det(g|_W)|=0
             \quad\text{for every support letter }g .
\]
The notation $g|_W$ refers to the induced action on a
subquotient. Repeated factors are listed with multiplicity.
\end{thm}

In particular, for an irreducible action the sole question
at zero drift is whether every letter has absolute
determinant one. No assumption of strong irreducibility
is needed. The quarter-turn example in Section~\ref{examples}
illustrates why this does not imply that all the letters
are isometries in a common metric.

\begin{thm}[The affine exception]\label{affine-exception}
Under the assumptions of Section~\ref{affine-test} with
$\gamma_s=0$, take a composition series for the original
linear action on $\R^d$. Write $d_W=\dim W$.
The strict test \eqref{saving} fails if and only if there
are numbers $0\le t_W\le d_W$ such that
\begin{equation}\label{character}
        \sum_W t_W=s,\qquad
        p_M(g)=\prod_W |\det(A|_W)|^{t_W/d_W}
                                \quad\text{almost surely}.
\end{equation}
For an irreducible action this is $p_M(g)=|\det A|^{s/d}$.
For $s=d$ it is $p_M(g)=|\det A|$ in every case.
\end{thm}

For a finite alphabet this gives a feasibility problem
with one linear equation per letter after taking logarithms
and one constraint on the sum. One must know that the
rate is zero. The assertion gives no algorithm for deciding
equality of a Lyapunov exponent with a prescribed real number.

\subsection{A formulation that includes both tests}

Use the tuple of Section~\ref{words}, with $d_j=\dim V_j$.
Allow a finite nonempty collection of arrays $a$, each row
decreasing weakly to the right with nonnegative entries.
Put
\[
 C(g)=\max_a\sum_{j=1}^J\sum_{i=1}^{d_j}
                      a_{ji}\log\sigma_i(g_j).
\]
This is a cost of the form \eqref{cost} on exterior powers,
using successive differences of the coefficients with
a final zero appended. Let $\mathcal P$ be the convex hull
of the arrays and all independent permutations within rows.
Use a composition series in each $V_j$ and give each
of its factors $W$ a group of $d_W$ slots in row $j$.
For $b\in\mathcal P$ let $t_W(b)$ be the sum in these slots.
The allocation of slots to factors is immaterial.

\begin{prop}\label{characters}
Assume the second log moment in Theorem~\ref{joint} and
$n^{-1}C(G_n)\to0$ almost surely. There is no word with
$C(g)<0$ if and only if some $b\in\mathcal P$ satisfies
\begin{equation}\label{central}
        \sum_{j,W} t_W(b)\,\delta_W(g)=0
               \quad\text{on the support},\qquad
        \delta_W(g)=d_W^{-1}\log|\det(g_j|_W)|.
\end{equation}
\end{prop}

Taking a single row $(1,0,\ldots,0)$ gives
Theorem~\ref{blocknorm}. For Theorem~\ref{affine-exception}
take a row with $q-1$ ones, $u$ and zeros, and a separate
one-slot row of weight one on the scalar $2^I$.
The convex hull for the first row is the slice of
$[0,1]^d$ of sum $s$, since every extreme point has at
most one coordinate strictly between zero and one.
Thus $t_W$ can be allocated equally inside each $W$.
An almost sure identity in the matrix and scalar holds
on their joint support by continuity. The same support
interpretation for strict inequalities proves the claim.

\subsection{Why the off-diagonal blocks disappear}

\begin{proof}[Proof of Proposition~\ref{characters}]
For a fixed word $g$ let $C_{\rm ev}(g)$ use decreasing
eigenvalue moduli in place of singular values, counting
algebraic multiplicities. Applying the spectral radius
formula to exterior powers gives
\begin{equation}\label{spectral}
       C_{\rm ev}(g)=\lim_{m\to\infty}m^{-1}C(g^m)\le C(g).
\end{equation}
The eigenvalue list in a row is the union of the lists
on its factors. Permuting entries and averaging inside
each factor shows $C_{\rm ev}(g)\ge\sum_{j,W} t_W(b)
\delta_W(g)$ for every $b\in\mathcal P$, by rearrangement.
The right side is additive on words. This proves the
sufficiency of \eqref{central}.

For necessity, if there is no strict word, \eqref{spectral}
gives the two-sided comparison
\begin{equation}\label{two-ev}
                       0\le C_{\rm ev}(g)\le C(g)
                         \quad\text{on all words}.
\end{equation}
Crucially, the first inequality comes from testing
\emph{all powers} of the word. Replacing a product by its
diagonal factors need not preserve a norm lower bound.

Let $R$ be the representation on the direct sum of all
the $W$, using just the induced actions. It retains every
eigenvalue list. Let $G$ be the algebraic identity
component of the real Zariski closure of the group
generated by the image letters. It is reductive. Indeed
its unipotent radical is normal in the full closure.
It has a nonzero fixed vector in each factor by
triangularization, taking real and imaginary parts if
necessary. In each factor the fixed space is invariant
under the whole group, hence equals the factor. The
direct sum is faithful on the image closure.

Return to the subgroup $H$ of the image group lying in
$G(\R)$. The finite quotient has open cosets in the image
group. The argument of Section~\ref{return} gives
independent return steps with finite second log moment
which generate a Zariski dense semigroup in $G$.
Indeed the image group is covered by finitely many cosets
of $H$, so $H$ is Zariski dense in $G$, and the Zariski
closure of an invertible matrix semigroup in the general
linear group is a group. Bounds on a quotient and its
inverse follow from those of the original letter by
using the quotient norm.

\medskip
\noindent\emph{The Gaussian support.}
Use the Jordan projection $\ell$ into a closed positive
chamber of the split Cartan space
\[
 \mathfrak a=\mathfrak a_{\rm z}\oplus\mathfrak a_{\rm ss}
\]
of $G$, with the two summands from the split center
and the derived group. Use base two coordinates.
For the product $R_n$ of $n$ return steps, the Jordan
projection central limit theorem
\cite[Theorem~2.3, (10)]{Aoun} gives
\[
          (\ell(R_n)-n\xi)/\sqrt n\ \Longrightarrow\ Z ,
\]
where the centered Gaussian $Z$ has linear support $E$
containing $\mathfrak a_{\rm ss}$. This is why the
passage to a connected reductive group was made.

Let $\omega_{ji}$ be the real split weights in the
row representations, with multiplicities, placed in the
corresponding slots of their factors. Write
\[
       L_b(x)=\sum_{j,i} b_{ji}\omega_{ji}(x),\qquad
                 f(x)=\max_{b\in\mathcal P} L_b(x).
\]
On the Jordan projection the weights give precisely the
logs of the eigenvalue moduli. Thus $C_{\rm ev}(g)=
f(\ell(R(g)))$ for every loop. The original number
of steps at the $n$th return is asymptotically
$n\E\tau$ almost surely. By \eqref{two-ev} and the zero
growth assumption, $f(\xi)=0$.

Call a vertex $b$ of $\mathcal P$ active if $L_b(\xi)=0$.
We have
\[
                \max_{b\ {\rm active}} L_b(x)\ge0
                                     \quad(x\in E).
\]
Otherwise a ball of positive Gaussian measure makes
all active forms strictly negative. On that bounded
ball all inactive forms still have a negative linear
drift at large $n$. The central limit theorem would
contradict \eqref{two-ev}. By finite-dimensional
separation, the convex hull of the active restrictions
$L_b|_E$ contains zero. Choose the corresponding
convex combination $b\in\mathcal P$. In particular
\begin{equation}\label{kills}
               L_b|_E=0,\qquad L_b(\xi)=0 .
\end{equation}

\medskip
\noindent\emph{Descent from loops to letters.}
Each $W$ splits into weight spaces $U$ for the maximal
real split torus in the center of $G$. These spaces are
invariant under $G$. On the split center the weights in
each $U$ agree. The sum of the weights in $U$ vanishes
on $\mathfrak a_{\rm ss}$ since a determinant character
is trivial on the connected derived group. Since $L_b$
also vanishes there, on $G(\R)$ we have
\[
 L_b(\ell(h))=\sum_{j,W,U} t_U(b)\,
              \frac{\log|\det(h|_U)|}{\dim U},
\]
where $t_U$ is the sum over the slots in $U$.
This is an additive homomorphism. Its value on a return
step has a second moment. By \eqref{kills} its sums divided
by $\sqrt n$ tend to zero in law. The ordinary scalar
central limit theorem and the law of large numbers make
the value identically zero almost surely. By continuity
it vanishes on support return steps, hence on $H$ by
the loop argument above.

The full image group normalizes $G$ and therefore
permutes the central weight spaces in each $W$.
Indeed the maximal real split subtorus of the center
is unique. This permutation action is transitive in
each $W$, since a proper orbit sum would contradict
irreducibility for the full group. All the spaces in
an orbit have equal dimension. Average the zero
identity on $H$ over conjugation by representatives of
the finite quotient. In $W$ the result is precisely
$t_W(b)\delta_W$. Thus \eqref{central} holds on $H$.
Its left side is now an additive homomorphism on the
full image group, and every element has a positive
power in $H$. This proves \eqref{central} on all
letters.
\end{proof}

\subsection{Consequences for the original linear action}

For $0<s<d$ and a strongly irreducible action the
exception \eqref{character} is equivalent, at zero
rate, to a single inner product making almost every
$A$ a similarity of ratio $p_M(g)^{1/s}$. Indeed in
the exceptional case put $B=2^{I/s}A$, so $|\det B|=1$.
Its ordered exponents sum to zero and their first $s$
terms, with interpolation, also sum to zero. By concavity
all exponents vanish. Unbounded projective image would
give a nondegenerate centered normal limit for the log
norm divided by $\sqrt n$, by \cite[Theorem~1.1]{BQ}.
This contradicts nonnegativity of that log norm. Thus the
condition numbers are bounded. Together with unit absolute
determinant this bounds products and inverses. Their closure
is a compact group, since a convergent subsequence of powers
and the inverse bound give positive powers approaching the
identity. Averaging an inner product proves the assertion.
The converse follows by determinants.

The test can produce an obstruction even when no single
factor has determinant of constant modulus. For the
upper triangular pair with $Y=-X$ from
Section~\ref{examples}, the two one-dimensional factors
each fluctuate. Taking $t_1=t_2=s/2$ gives
\eqref{character}. With independent $X,Y$ the linear
system would force $t_1=t_2=0$, which rules out the
exception without examining a word of length three.

In self-affine dimension a related rigidity phenomenon
is the characterization of Bernoulli equilibrium by
Morris and Sert \cite{MS}. Here we fix a law and its
zero growth rate. We impose no equality with the affinity
dimension of a set. The certificate concerns a uniform
lower bound on word costs, and by itself has no implication
of absolute continuity.

\addtocontents{toc}{\protect\routehead{A quadratic-form test at integer dimensions}}
\section{A finite-horizon proof at integer dimensions}\label{si-start}

The proof above determines a fluctuation constant. For
many applications only a qualitative conclusion is needed,
namely that a single set of full probability is negligible
for all Lipschitz observations of the indicated dimension.
Here we give a second route to that conclusion. It uses
compactness, finite words and second moments of vectors
in the bounded case. There is no input on boundary
measures, martingale approximation or asymptotic
fluctuations. It also gives a short explanation of why
a common quadratic form is the exception.

In this part let $T_i$ be finitely many invertible
linear maps of a real normed space $V$ of finite positive
dimension, sampled with probabilities $p_i>0$. Write
$P_n=T_{i_n}\cdots T_{i_1}$, $P_0=1$, and use the rate
\[
              \chi(T)=\inf_{n\ge1}
                   n^{-1}\E\log\|P_n\|.
\]
This is a limit by subadditivity, and it is finite by
invertibility and finiteness of the alphabet.
Call the family isometric if it preserves a common positive
definite quadratic form. The given norm on $V$ need not
come from an inner product.

\begin{thm}\label{finite}
For every $l,\eps>0$ there is a finite $n$ with
\begin{equation}\label{survival}
       \pr\{\|P_j\|>l\text{ for }0\le j\le n\}<\eps
\end{equation}
in either of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\chi(T)<0$.
\item $\chi(T)=0$, the family is strongly irreducible
and it is not isometric.
\end{enumerate}
For an isometric family \eqref{survival} fails for
small $l,\eps$. A family is isometric exactly when its
products and their inverses are uniformly bounded.
\end{thm}

For the strict case choose $b$ with $\E\log\|P_b\|<0$.
Differentiating the finite sum $\E\|P_b\|^\theta$ at zero
gives a negative derivative, so for some $\theta>0$
its value is $\rho<1$. Submultiplicativity and independence
bound the probability in \eqref{survival} at time $kb$
by $l^{-\theta}\rho^k$.

For the rest of the argument suppose that the family
is strongly irreducible and \eqref{survival} fails. Fix
$l,\alpha>0$ such that for every $n$ the probability on
the left is at least $\alpha$.

\subsection{From the operator to every direction}

\begin{lem}\label{transferop}
There is $r>0$ such that for all unit vectors $x$ and
all $n$,
\[
        \pr\{\|P_jx\|>r\text{ for }0\le j\le n\}\ge r .
\]
\end{lem}
\begin{proof}
There is an integer $m\ge1$ such that, given nonzero
operators $B,C$, one can insert a word $w$, possibly
empty, with
\begin{equation}\label{bridge}
 |w|\le m,\quad p_w\ge1/m,\quad
 \|T_w\|\,\|C\|\,\|B\|\le m\|CT_wB\|.
\end{equation}
Indeed the orbit of a nonzero vector in the image of
$B$ spans $V$, so some word makes the product nonzero.
Use compactness of the two unit spheres of operators and
rescale. Here $T_w$ acts in chronological order, the
first letter on the right, and $p_w$ is the product
of its probabilities.

Set $E(y,a,D)=\{\|Dy\|\le a\|D\|\}$. For any fixed $y$
and $a>0$ we claim
\begin{align}
 \alpha\le {}&
    \pr\{\|P_jy\|>al/m\text{ for }0\le j\le n\}\notag\\
    &+m\sum_{k=0}^m\pr\{E(y,a,P_{n+k})\}.
                                                        \label{pay}
\end{align}
Stop the vector at its first failure by time $n$, keeping
only prefixes where the operator has stayed above $l$ so
far. At time $j$ of stopping, put $B=P_j$. For any
independent remaining product $C$ of length $n-j$,
\eqref{bridge} gives
\[
      \|CT_wBy\|\le \|C\|\|T_w\|\,al/m
                          \le a\|CT_wB\|.
\]
For each possible length $k$, insert $k$ independent
letters ahead of $C$. Summing over lengths, the conditional
probability of the last inequality is at least $1/m$
since one word suffices, even if it depends on $C$.
After averaging, for a fixed $k$ the retained stopping
prefixes are disjoint in a word of length $n+k$.
Their contributions are therefore bounded by the
single terminal probability in \eqref{pay}. This is why
there is no factor of $n$.

Write $d'=\dim V$. For fixed unit $x$, choose $N$ words
$u_j$ such that the $T_{u_j}x$ are in general linear
position, meaning every subfamily of at most $d'$ is
independent. This is possible by avoiding the spans of
previous subfamilies of size less than $d'$. Indeed if the
orbit lay in a finite union of proper subspaces, take such
a cover with lexicographically minimal counts of components
from the largest dimension down. In each component the
orbit points cannot be covered by finitely many proper
subspaces of that component. Each letter therefore sends
it into another component. This gives a nonzero invariant
finite union, a contradiction.

The kernel of a nonzero operator contains at most $d'-1$
of the resulting vectors. By compactness of the operator
unit sphere there are $a>0$ and a neighborhood of $x$
such that, for each $z$ in the neighborhood and each
nonzero $D$, at most $d'$ of the tests $E(T_{u_j}z,a,D)$
hold. Otherwise one could pass to a convergent subsequence
with a fixed offending subfamily. Take $N$ large enough
that $m(m+1)d'<N\alpha/2$. Sum \eqref{pay} over the
vectors $T_{u_j}z$. At least one survives at level $al/m$
with probability at least $\alpha/2$.

Prepending the corresponding $u_j$ costs only its
probability. The finitely many partial products along
these prefixes are nonzero on $x$, with a uniform
positive lower bound near $x$. We thus obtain the
assertion in a neighborhood, with a common lower bound
for both the threshold and the probability, even though
the chosen prefix may depend on $z$ and $n$.
A finite cover of the vector unit sphere finishes the proof.
\end{proof}

\section{Positive drift from persistent survival}\label{unb}

For any current nonzero vector let $S_j$ be the change of
its log norm in the next $j$ steps. By Lemma~\ref{transferop}
there are $B>0$ and $\beta>0$ such that
\[
       \pr\{\min_{0\le j\le n}S_j>-B\}\ge\beta
\]
uniformly in the vector and the horizon. A single step
decreases log norm by at most some $J\ge0$.

First, uniformly in both parameters,
\begin{equation}\label{debt}
                     \E(-S_n)_+\le C=(B+J)/\beta .
\end{equation}
Indeed consider the first descent to $-B$ or below.
If it never occurs by time $n$, the deficit is at most
$B$. Otherwise it costs at most $B+J$ at the descent
plus the subsequent deficit relative to the new start.
The latter has conditional expectation at most $C$ by
induction on $n$. Thus $B+(1-\beta)(J+C)\le C$
is sufficient.

Suppose the products are unbounded. For every nonzero
vector its orbit is unbounded, since vectors with bounded
orbit form an invariant subspace and bounded orbits of
a basis would give bounded operators. Hence for any
fixed $R>0$ there are $m,\delta>0$ such that from
any unit vector a word of length at most $m$ gives a
log gain of at least $R+2B$, with probability at
least $\delta$. Use compactness as before, first
seeking a strictly larger gain.

From anywhere in the open strip $(-B,R+B)$ such a word
forces exit. Conditioning at successive blocks of length
$m$ shows that the probability of staying in the strip
through $km$ steps is at most $(1-\delta)^k$. Choose
$n=km$ so this is at most $\beta/2$. Therefore the
probability of reaching $R+B$ or higher before hitting
the lower barrier and by time $n$ is at least $\beta/2$.
At this first upper exit, with conditional probability
at least $\beta$ the future log change stays above $-B$
until time $n$. It follows that
\[
                         \E(S_n)_+\ge R\beta^2/2 .
\]
By taking $R$ sufficiently large relative to \eqref{debt},
we find a fixed length $b$ at which every nonzero starting
vector has expected log gain at least one.
For any positive integer $n$, iterating this lower bound
$n$ times and splitting the operator product instead into
$b$ blocks of length $n$ gives
\[
       n\le \E\log\|P_{nb}\|\le b\,\E\log\|P_n\| .
\]
This forces $\chi(T)>0$.

Thus under the hypotheses at equality, failure of
\eqref{survival} implies that the family of products is
bounded. Notice the use of the first descent in
\eqref{debt}. A lower bound for the probability that the
terminal norm is large would not give the same uniform
bound on the expected deficit.

\section{A common quadratic form}\label{ell}

Assume the products are bounded and the conclusion of
Lemma~\ref{transferop} holds. Start with any positive
definite quadratic form $Q_0$, put
\[
           Q_n(x)=\E Q_0(P_nx),\qquad
           (\mathcal P Q)(x)=\sum_i p_i Q(T_ix).
\]
All $Q_n$ are uniformly bounded on the unit sphere and
uniformly bounded below there by a positive constant.
Indeed $Q_0(v)\ge a\|v\|^2$ gives the lower bound $ar^3$
by the lemma. Also $Q_{n+1}=\mathcal P Q_n$.
The Ces\`aro averages have a limit point $Q$ in the
finite-dimensional space of forms. The endpoint terms
in the telescoping sum give $\mathcal P Q=Q$ and the
lower bound persists.

For any $z\ne0$ choose $y$ in the compact closure of its
orbit where $Q$ is maximal. All $T_i y$ are still in this
closure. Positivity of the probabilities and harmonicity
give $Q(T_i y)=Q(y)=c>0$ for all $i$. Iteration puts $y$
in the compact set
\[
              X_c=\{x:Q(T_wx)=c\text{ for all words }w
                          \text{ including the empty word}\}.
\]

\begin{lem}\label{back}
For every $i$ one has $T_i^{-1}X_c=X_c$.
\end{lem}
\begin{proof}
Forward invariance is immediate. In the space of pairs
$(D,b)$ of a quadratic form and a scalar, take the linear
subspace defined by the conditions $D(x)=b$ for all
$x\in X_c$. Pullback $(D,b)\mapsto(D\circ T_i,b)$
preserves this subspace by forward invariance, and is
injective by invertibility. It is thus onto the subspace.
If $T_i u\in X_c$, every equation valid on $X_c$ holds
at $u$, by writing it as the pullback of another such
equation. This applies in particular to all equations
defining $X_c$.
\end{proof}

By irreducibility the nonzero set $X_c$ spans $V$. Its
boundedness and Lemma~\ref{back} give a common bound on
inverse products by testing a basis from $X_c$. This
argument is related to quadratic level sets in the theory
of semigroups of constant spectral radius, where
Protasov and Voynov \cite[Theorem~2]{PV} prove simultaneous
orthogonality for the nonsingular elements of an irreducible
semigroup of that kind.

To finish, the two-sided bounds alone imply that the
family is isometric, even without irreducibility.
Indeed they directly give the positive lower bound for
$Q_n$ used above. Fix any $z\ne0$ and redo the maximum
construction. Take $T_{w_j}z\to y$. Lemma~\ref{back}
gives $T_{w_j}^{-1}y\in X_c$, and
\[
      \|z-T_{w_j}^{-1}y\|\le C\|T_{w_j}z-y\|\to0.
\]
Thus $z\in X_c$ and $Q(T_i z)=Q(z)$ for all $i$.
The harmonic form was chosen before $z$, so it is a
common positive definite form. The converse follows
by equivalence of norms, and the lower bound on product
norms rules out \eqref{survival} for small $l,\eps$.
This completes Theorem~\ref{finite}.

\section{A cover by alternating forms}\label{nets}

\subsection{Measuring an affine cylinder by forms}

Let $E$ be any finite-dimensional real normed space. On
continuous alternating $r$-forms use the supremum norm
over unit inputs. Write $A^*$ for the pullback in degree
$r$. At integer $1\le r\le\dim E$ the induced operator
norm is comparable, with fixed factors, to the product
of the first $r$ singular values for any Euclidean
structure. Indeed on alternating forms with the Euclidean
exterior norm this follows by singular value decomposition,
and we can change norms after taking the entire product.

For the proof we need only the following covering estimate
in the given norm. Its constant does not involve the
ambient dimension.
\begin{lem}\label{cap}
Suppose $X\subset E$ is nonempty compact and $M>0$.
Assume
\[
 |\omega(v_1,\ldots,v_r)|\le M\|\omega\|
       \qquad(v_j\in X)
\]
for every alternating $r$-form. Then $X$ can be covered
by $N$ balls of a common radius $t>0$ with $Nt^r\le C_r M$,
where $C_0=1$ and $C_{r+1}=3\cdot2^{r+1} C_r (r+1)2^r$.
\end{lem}

\begin{proof}
In degree zero a constant form gives $M\ge1$.
Assume the hypothesis in degree $r+1$.
Take $x\in X$ of largest norm $R$. For $R=0$ use a
single small ball. Otherwise choose a norming functional
$f$ with $\|f\|=1$, $f(x)=R$, and put
$Pz=z-f(z)x/R$. Then $\|P\|\le2$ and $Px=0$.
For any $r$-form $\omega$ the form
$\Omega=f\wedge P^*\omega$ has norm at most
$(r+1)2^r\|\omega\|$, by expansion in the argument
of $f$. Moreover
\[
 \Omega(x,v_1,\ldots,v_r)=R\omega(Pv_1,\ldots,Pv_r).
\]
Thus $PX$ has the degree $r$ bound $M(r+1)2^r/R$.
Use its cover from the induction hypothesis, of radius
$h$. If $h\le R$, take at most $3R/h$ grid points on
$[-R,R]$ at covering radius $h$. Adding their multiples
of $x/R$ to each transverse center gives a cover of
$X$ at radius $2h$ with the claimed cost. If $h>R$
use one ball at radius $R$, since the transverse
$r$-cost is already at least $R^r$.
\end{proof}

\begin{thm}\label{lean-end}
Let $\mu$ be stationary for finitely many affine maps of
$E$ with invertible linear parts $A_i$ and positive weights
$p_i$. Let $U_i=A_i^*$ in degree $r$ and
$T_i=p_i^{-1}U_i$. If
\[
            H(p)+\chi(U)<0,\qquad
            H(p)=-\sum_i p_i\log p_i,
\]
then $\mu$ is carried by a countable union of compact
$\HH^r$-null sets. The same conclusion holds at equality
if $U$ is strongly irreducible and $T$ is not isometric.
\end{thm}

\begin{proof}
Pullback reverses products, so $P_n$ for these $T_i$
is the pullback of the forward affine cylinder's linear
part divided by its probability. At every length $n$
the mean log norm increases by exactly $nH(p)$ under this
rescaling, and scalar factors preserve strong
irreducibility. Thus Theorem~\ref{finite} applies.

Fix $\eps>0$. Take a closed ball about zero of radius
$R\ge1$ and mass at least $1-\eps$. Stop at the first
product with $\|P_j\|\le l$, cutting off at a finite time
$n$ for which the missed probability is below $\eps$.
The image of the ball under the linear part of a stopped
word $w$ meets the hypothesis of Lemma~\ref{cap} with
$M=l p_w R^r$. Translation preserves the covering cost.
The finite union $K$ of these affine images is compact
and has a finite ball cover with sum of the $r$th powers
of diameters at most $2^r C_r lR^r$, since the stopped
words are prefix-free. Iterating stationarity along
this finite tree gives $\mu(K^c)\le2\eps$. This uses the
original stationary law at the leaves. There is no
requirement that the largest axis of every cylinder shrink.

Taking a sequence of such sets with summable missed
probabilities of arbitrarily small total and costs tending
to zero gives a compact intersection with that small a loss
of mass. Its Hausdorff measure vanishes since $r>0$ and
the total diameter cost forces the mesh to zero.
Use a countable union to obtain full probability.
\end{proof}

For $r<\dim E$ the isometric exception is precisely a
common inner product on $E$ in which the $A_i$ are
similarities of ratios $p_i^{1/r}$. To see this normalize
each $A_i$ by that ratio. Uniform two-sided bounds on the
$r$th exterior products bound every product of $r$
distinct singular values above and below. Comparing two
products with $r-1$ common indices bounds all singular
value ratios, hence the individual singular values and
their inverses. Apply the last part of Theorem~\ref{finite}
to the normalized original matrices. The converse follows
by taking exterior powers. In top degree the test concerns
only the absolute determinants.

\addtocontents{toc}{\protect\routehead{A finite-alphabet proof of the one-word criterion}}
\section{Replacing one block}\label{change}

We now recover the sign of the iterated logarithm gain for
\emph{every} finite alphabet by a separate argument. It
applies, for example, when two quotients have equal
exponents and are joined by a triangular extension. It gives
a quantitative bound even before passing to a limit. The
only result from the preceding arguments we need for the
matrix estimate is the finite-word geometry used in
Lemma~\ref{transferop}. We use natural logarithms for this
part, through Section~\ref{observed}. Put
\[
  \omega(x)=\sqrt{x_+}\,
       \sqrt{\ln\max(1,\ln\max(1,x))}.
\]
Write $W_n$ for a random word of length $n$ in the original
alphabet, with independent letters of law $p$, and
$T_w=T_{i_k}\cdots T_{i_1}$ for $w=i_1\cdots i_k$.

\begin{thm}\label{finite-multi}
In \eqref{cost} use natural logs, finite support, and
arbitrary norms. Use $\lambda_j=\inf_{n\ge1} n^{-1}
\E\ln\|T^{(j)}_{W_n}\|$. Write $f(w)$ for the resulting
cost. Assume $\overline F\le0$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f(w)<0$ for one word.
\item For some $k\ge1$, $B\ge1$ and $C>0$ we have
\begin{equation}\label{moderate-word}
    \pr\{f(W_{nk})\le-z\}\ge \tfrac14\exp(-C z^2/n)
           \quad\text{whenever } B\sqrt n\le z<n/2 .
\end{equation}
\item There is $c>0$ such that almost surely
$\liminf_n(f(W_n)+c\omega(n))=-\infty$.
\end{enumerate}
If $\overline F<0$ the first assertion holds automatically.
In either case, and indeed for any $\overline F$, the cost
on every interval in the first $n$ letters is its length
times $\overline F$ up to $o(n)$ almost surely, uniformly
over the intervals.
\end{thm}

The fixed $k$ in \eqref{moderate-word} is a block size.
It may depend on the system. We shall use the bound only
at a sparse sequence of scales. No asymptotic independence
between the good prefixes will be needed.

\subsection{An estimate stable under composition}

Consider a real function $g$ on words, with $g(\varnothing)=0$
and $g(uv)\le g(u)+g(v)$. For a fixed nonempty word $w$ of
length $k$ sample independent blocks of length $k$ with law
\[
        Q_t=(1-t)p^{\otimes k}+t\delta_w,\qquad 0<t<1 .
\]
Write $U_N$ for their concatenation through block $N$.
We ask for a number $A\ge0$ such that, whenever
$g(w)+s\le-A$, some $K=K(w,s)$ satisfies
\begin{equation}\label{controlled}
       \E_{Q_t}\big(g(U_N)+tsN\big)_+^4\le K N^2
                         \quad(N\ge1,\ 0<t<1).
\end{equation}
The important uniformity is in $t$, after $w$ and the real
number $s$ are fixed. Say $g$ admits rate $a$ if
$g(u)-a|u|$ satisfies this condition. If a rate is
admitted then so is any larger rate. In fact increasing it
by $d$ allows the use of $s-kd$ in the old estimate and
leaves a nonpositive term $-(1-t)Nkd$.

Rates add under addition of costs. For centered costs
$g_1,g_2$ take $A=A_1+A_2$ and, given $s$, put
$s_1=-A_1-g_1(w)$ and $s_2=s-s_1$. The two bounds combine
by $(x+y)_+^4\le8(x_+^4+y_+^4)$ under the same $Q_t$.
Rates scale by nonnegative constants. For a maximum take
the larger rate on both sides, then use the same $s$ and
the larger threshold. Thus the common alphabet in
Theorem~\ref{finite-multi} causes no difficulty.

\begin{lem}\label{edge}
Suppose $g$ is subadditive, vanishes on the empty word and
$\E g(W_n)_+^4\le K n^2$ at dyadic lengths. Put
\[
        E_g(w)=\max\{g(u)_+:u\text{ a prefix or suffix of }w\}.
\]
Then $\E E_g(W_n)^4\le C K n^2$ at dyadic lengths.
The original fourth moment bound therefore holds at all
lengths with a new absolute constant. The function $E_g$
is again subadditive and vanishes on the empty word.
\end{lem}
\begin{proof}
For the two halves $u,v$ of a word,
\[
  E_g(uv)\le\max(E_g(u),E_g(v))+\max(g(u)_+,g(v)_+).
\]
Indeed a prefix extending across the division is a whole
first half and a prefix of the second, and likewise for a
suffix. This argument also gives $E_g(uv)\le E_g(u)+E_g(v)$.
Use $(a+b)^4\le(3/2)a^4+2000b^4$ for $a,b\ge0$.
For lengths $2n$ the new expectation is bounded by three
times that at length $n$ plus $4000K n^2$. Induct using
$3<4$, starting with length one. To recover an arbitrary
length append fresh letters up to the next power of two
and retain the original prefix.
\end{proof}

Apply the lemma on the block alphabet to
$g(U_N)+tsN$. Thus it suffices to prove \eqref{controlled}
for dyadic $N$. Also any centered cost satisfying
\eqref{controlled} has fourth moment $O(n^2)$ for its
positive part under the original law. Use a one-letter
word and sufficiently negative $s$, then let $t\downarrow0$
at each fixed $n$ in the finite sum.

\subsection{How to handle a finite orbit of subspaces}

\begin{prop}\label{response}
For every finite family of invertible maps of a
finite-dimensional nonzero normed space, the cost
$\ln\|T_w\|$ admits its rate
$\inf_{n\ge1} n^{-1}\E\ln\|T_{W_n}\|$.
\end{prop}

Scale every letter by the same scalar. It suffices to
establish \eqref{controlled} when the rate is nonpositive.
First suppose the action is irreducible in the usual
linear sense. Among nonzero subspaces with finite forward
orbit choose one of least dimension. Let $\mathcal U$ be
its orbit, including itself. The letters permute
$\mathcal U$ transitively as a semigroup, and its members
span $V$. For each $U\in\mathcal U$ the words returning
$U$ to itself act strongly irreducibly on $U$. Otherwise
there would be a nonzero proper subspace of $U$ with
finite orbit under the returns. Its whole forward orbit
would be finite. Indeed for each possible target of $U$
choose a fixed word taking it back to $U$, and undo this
word after applying the return. This contradicts minimality.

\begin{lem}\label{oscillation}
On the nonzero vectors in $\bigcup\mathcal U$ the functions
\[
    v_n(x)=\E\ln(\|T_{W_n}x\|/\|x\|)
\]
have uniformly bounded oscillation, independently of $n$.
\end{lem}
\begin{proof}
First take unit $x,y\in U$. We claim that for some
$a,\beta>0$ independent of $U,x,y,n$,
\begin{equation}\label{ratio}
   \pr\{\|T_{W_j}x\|>a\|T_{W_j}y\|,\ 0\le j\le n\}
                                                 \ge\beta .
\end{equation}
Here $W_j$ are the prefixes of the same word.
By ordinary irreducibility, the insertion argument
\eqref{bridge} applied to a rank-one operator gives
a common $m$ such that for each nonzero $z$ and
invertible $C$ there is $u$ with
\[
 |u|\le m,\quad p_u\ge 1/m,\quad
 \|C\|\,\|T_u\|\,\|z\|\le m\|CT_u z\|.
\]
Consequently for arbitrary nonzero $x',y'$ and $a'>0$,
\begin{align*}
 &\pr\{\|T_{W_j}x'\|\le (a'/m)\|T_{W_j}y'\|
                 \text{ for some }j\le n\}\\
 &\hspace{8mm}\le m\sum_{k=0}^m
       \pr\{\|T_{W_{n+k}}x'\|\le a'\|T_{W_{n+k}}y'\|\}.
\end{align*}
Stop at the first such $j$, use $z=T_{W_j}y'$ and let
$C$ be the remaining product. The prefixes are disjoint
at each insertion length just as in \eqref{pay}.

Choose $N>2m(m+1)\dim U$ return words $u_i$ with the
images $T_{u_i}x$ in general position in $U$.
For every invertible $D$, at most $\dim U$ of these
vectors have image under $D$ of norm at most a small
fixed multiple of $\|D|_U\|$. This persists near $x$
by compactness on the unit sphere of operators from $U$
to $V$. The vectors $T_{u_i}y$ lie in $U$ and have bounded
norm. Thus for $a'$ small we may use this count for
the terminal comparisons with $x'=T_{u_i}x$,
$y'=T_{u_i}y$. Averaging over the $N$ choices gives
one with failure probability at most $1/2$. Prepend that
word. The ratios along the chosen initial word are
bounded below by a positive constant too. Compactness
and finiteness of $\mathcal U$ prove \eqref{ratio}.

Starting at the first failure of the ratio test, both
current vectors still lie in one member of $\mathcal U$.
Normalize each and restart. Since log ratios have bounded
jumps, the argument of \eqref{debt} bounds $v_n(y)-v_n(x)$
uniformly. Denote this bound by $D_0$.

For the comparison between different members choose a
representative unit vector in each. At time $n$ let
$M,m'$ be the largest and smallest values of $v_n$ on
these representatives. From the maximizing component
a fixed word of length $l$ and probability $p_0>0$ reaches
the minimizing component. There are only finitely many
such ordered pairs. If $J$ bounds absolute one-letter
log changes, computing $v_{n+l}$ on the maximizing
representative in two orders gives
\[
 M-lJ\le lJ+p_0m'+(1-p_0)M+D_0 .
\]
This bounds $M-m'$ uniformly and proves the lemma.
\end{proof}

The restriction of the oscillation estimate to the finite
orbit matters. For example take random signed logarithmic
weights $X,-X$ on two axes and independently permute the
axes with equal probabilities. With $X$ an independent
fair sign, each axis has expected log gain zero, while a
vector with both components nonzero gains order $\sqrt n$
in expectation. The ordinary action is irreducible.

\subsection{Small drift at a bounded price}

\begin{proof}[Proof of Proposition~\ref{response}]
In the irreducible case write $D$ for the oscillation
bound of Lemma~\ref{oscillation}. Given $\eps>0$ choose
$L_0\ge1$ such that $\E\ln\|T_{W_{L_0}}\|\le L_0\eps$.
Fix $x_0$ in the domain of the lemma and put
\[
     h(x)=\frac1{L_0}\sum_{j=0}^{L_0-1}(v_j(x)-v_j(x_0)),
       \qquad H(x)=\ln\|x\|+h(x).
\]
Then $|h|\le D$. Under the original law the one-step
conditional change in $H$ has expectation
$v_{L_0}(x)/L_0\le\eps$, by telescoping.

Take $A=2D+1$ in \eqref{controlled}.
For the fixed word $w$ and number $s$ take $\eps=t/k$.
Let $X_j$ be the vector after $j$ blocks under $Q_t$.
The conditional expected increment of
$H(X_j)+tsj$ is at most
\[
      (1-t)k\eps+t(\ln\|T_w\|+2D+s)\le0 .
\]
All the increments are bounded in absolute value by a
constant independent of $t$, even though $L_0$ may tend
to infinity. If $Y_j=H(X_j)-H(X_0)+tsj$, first
$\E(Y_j)_+^2=O(j)$, then $\E(Y_j)_+^4=O(j^2)$.
Indeed for $|d|\le J'$,
\[
 (y+d)_+^2\le y_+^2+2y_+d+d^2,\qquad
 (y+d)_+^4\le y_+^4+4y_+^3d+C_{J'}(1+y_+^2).
\]
Take conditional expectations and sum in $j$.
Starting from a finite spanning family of unit vectors
in $\bigcup\mathcal U$ gives \eqref{controlled} for the
operator, since its norm is bounded by a constant times
the largest image norm on that family.

Now induct on dimension. For a proper nonzero invariant
subspace write the matrices in upper triangular blocks,
using the subspace and the quotient on the diagonal.
With the induced norms each diagonal product has norm
at most that of the full product. Both rates are
nonpositive. Use the larger of the two thresholds in
\eqref{controlled}. A fixed splitting identifies the
quotient with a complement, at bounded cost. Equivalently,
if a different norm on the complement is used, enlarge
the threshold by the fixed comparison cost in log norms.

On the block alphabet let $g_1,g_2$ be the two diagonal
log costs with $ts$ added per block. For $N$ blocks,
\[
  \ln\|T_{U_N}\|+tsN
       \le C+\ln(N+1)+E_{g_1}+E_{g_2},
\]
where the last two functions are evaluated on the $N$
blocks. Indeed the off-diagonal entry is a sum of $N$
products. Each uses a suffix on the first diagonal,
a single transition and a prefix on the second.
The transition matrices for fixed $k$ and the missing
single $ts$ are bounded uniformly in $t$.
The two pure diagonal terms satisfy the same bound.
Lemma~\ref{edge} and $(1+\ln(N+1))^4=O(N^2)$ complete
the induction.
\end{proof}

\section{From a single rare word to almost sure savings}\label{finite-lil}

\subsection{Returning to the original law}

Suppose $g$ satisfies \eqref{controlled} and $g(v)<0$.
Choose $w$ a sufficiently high power of $v$ that
$g(w)+1\le-A$. Let $k=|w|$ and take $s=1$. For
$B\sqrt n\le z<n/2$ use $t=2z/n$. By \eqref{controlled}
the probability under the replacement law of
$g(U_n)>-z$ is at most $K n^2/z^4\le1/2$ for large
enough fixed $B$. Under the original law the likelihood
ratio of one replaced block has second moment
$1+t^2(p_w^{-1}-1)$. Cauchy--Schwarz gives
\[
 \pr\{g(W_{nk})\le-z\}\ge
   \tfrac14(1+t^2(p_w^{-1}-1))^{-n}
      \ge\tfrac14\exp(-4z^2/(np_w)).
\]
Unlike a long prescribed run, this replacement needs
only a quadratic change in the logarithm of probability.

\subsection{A divergent series of opportunities}

Choose $b>0$ so small that $Cb^2\le1$ in
\eqref{moderate-word}. Set $n_j=2^j$, $m_j=kn_j$,
$z_j=b\sqrt{n_j\ln j}$. The next $m_j$ letters have
cost $\le-z_j$ with probability at least $1/(4j)$ for
large $j$. Meanwhile
\[
          \pr\{g(W_{m_j})>z_j/2\}=O((\ln j)^{-2})
\]
by the original fourth moment bound.
Choose $c>0$ independent of the level $A'$ so that
$c\omega(2m_j)\le z_j/4$ eventually. Once $z_j/4\ge A'$,
a prefix of cost at most $z_j/2$ followed by this
successful new block reaches $g(W_{2m_j})+c\omega(2m_j)
\le -A'$.

If the probability of avoiding this boundary through
every finite time stayed at least $\eps>0$, then for
large $j$ the surviving prefixes at $m_j$ of cost at
most $z_j/2$ would have total probability at least
$\eps/2$. Independence of the new block would cut the
surviving mass by at least $\eps/(8j)$ between $m_j$
and $m_{j+1}$. This is impossible. The prefix error only
has to tend to zero. It need not be summable.
Take the levels $A'=1,2,\ldots$ to get the almost sure
statement, since finitely many times have a finite
minimum.

Apply these arguments to $g=f$ in Theorem~\ref{finite-multi}.
By Proposition~\ref{response} and closure under the operations
in \eqref{cost}, $f$ admits rate $\overline F$ and hence
rate zero when $\overline F\le0$. Either probabilistic
conclusion implies a negative word. For $\overline F<0$
the fourth moment estimate for $f(W_n)-n\overline F$
forces a negative value for large $n$.

\subsection{All subintervals from two applications of a maximum}

Here is a way to recover the rates on almost every path
using the same one-sided fourth moments. It also explains
why the infima of expectations are sufficient input for
the geometric statements.

\begin{prop}\label{all-words}
Let $g$ satisfy \eqref{controlled} with the subadditivity
and normalization there. If $\E g(W_n)\ge0$ for every $n$,
then
\[
    \E\max_{W_n=uxv}|g(x)|=O(\sqrt n).
\]
Almost surely this maximum is $O(\sqrt n(1+\ln n)^2)$.
\end{prop}
\begin{proof}
For any splitting $w=uxv$,
\[
 |g(x)|\le 2E_{E_g}(w)-g(w).
\]
Indeed $x$ is a suffix of a prefix, so $g(x)\le E_{E_g}(w)$,
which also dominates $g(w)$. For the opposite sign
use $g(w)\le g(u)+g(x)+g(v)$. By Lemma~\ref{edge}
applied twice, $E_{E_g}$ has fourth moment $O(n^2)$ at
dyadic lengths. Take expectations in the display and use
the sign of the mean. The maximum over intervals increases
with the length of the ambient prefix, so extension to
the next dyadic length gives the first assertion.
At lengths $4^j$ use Markov's inequality with threshold
$j^2 2^j$. Borel--Cantelli and monotonicity finish the proof.
\end{proof}

For $g(w)=f(w)-|w|\overline F$, any maximizing branch
in the formula for $\overline F$ gives the required sign
of the mean by the definition of each rate.
This proves the last assertion of
Theorem~\ref{finite-multi}. The proof uses $o(n)$ errors
on intervals of arbitrary length inside a word of length
$n$. For short intervals this yields no small relative
error. Nor is it the approximation at scale $o(\sqrt n)$
by a martingale in Corollary~\ref{simul}.

\section{One cover in two consecutive degrees}\label{bridge-cost}

Here is the geometric step allowing a nonintegral exponent
in the finite proof. Write $U_j(B)$ for pullback by $B$ on
alternating $j$-forms, with the norm of Section~\ref{nets}.
We begin with an exact comparison. In particular the
strict inequality in a one-word test needs no buffer.

\begin{lem}\label{exact-volume}
For an invertible operator on a real Euclidean space,
\[
        \|U_j(B)\|=\prod_{l=1}^j\sigma_l(B)
                  \qquad(0\le j\le\dim E).
\]
\end{lem}
\begin{proof}
Euclidean isometries act isometrically, so take a positive
diagonal matrix with decreasing entries $s_l$. The
functional evaluating forms on the first $j$ basis vectors
is nonzero and is an eigenvector of the dual of $U_j$ with
eigenvalue $\prod_{l=1}^j s_l$. This gives one inequality.

For the other, consider stretching a single axis by a
factor $a\ge1$, with matrix $S_a$. For every form and every
tuple of arguments its evaluation after pullback is affine
in $a$. Indeed all terms containing the distinguished axis
twice vanish by alternation. Therefore
\[
       U_j(S_a)=\frac{1+a}2\,I+\frac{1-a}2\,U_j(S_{-1}).
\]
Reflection is an isometry, so the operator norm is at most
$a$, regardless of the degree. For $j\ge1$, clip the
diagonal entries at $s_j$. The clipped operator costs
at most $s_j^j$ by multilinearity. Restore each of the
first $j$ axes using the bound just proved. This gives at
most $s_j^j\prod_{l\le j}(s_l/s_j)$, as claimed.
Degree zero is immediate.
\end{proof}

In an arbitrary finite-dimensional norm put
\[
   V_s(B)=\|U_r(B)\|^{1-t}\|U_{r+1}(B)\|^t,
             \qquad s=r+t,\quad r\in\mathbb N_0,\quad 0<t\le1 .
\]
Here $\mathbb N_0$ includes zero. Assume $s\le\dim E$.
Lemma~\ref{exact-volume} gives exactly $\varphi^s$ in the
Euclidean case. Changing the norm multiplies $V_s$ by
bounded factors on the entire product. This preserves
the rate and the \emph{existence} of a strict word by
taking powers. The word itself can change.

\begin{lem}\label{adjacent}
Under the hypotheses of Lemma~\ref{cap} in both degrees
$r,r+1$, with bounds $M_r,M_{r+1}>0$, a single cover by
$N$ balls of the same radius $h>0$ satisfies
\[
                 Nh^j\le C_j M_j\quad(j=r,r+1).
\]
\end{lem}
\begin{proof}
For degrees zero and one, one ball of radius $M_1$ works
by duality and $M_0\ge1$. For the induction take the
same $x,f,P,R$ as in Lemma~\ref{cap}. If $R=0$ use one
sufficiently small ball. Otherwise both degree bounds
decrease by one in the transverse space with the respective
factors $j2^{j-1}/R$. Use the simultaneous transverse
cover. When its radius is at most $R$, the same grid
lifts both estimates. When it exceeds $R$, both transverse
bounds dominate $R^{j-1}$ in their respective degrees,
so the single ball of radius $R$ works in both estimates.
\end{proof}

Use the gauge
\[
         H_{s,c}(h)=h^s\exp(c\,\omega(-\ln h))
                    \quad(h>0),\qquad H_{s,c}(0)=0 .
\]
Only values near zero matter to the associated Hausdorff
measure, denoted by $\HH^{H_{s,c}}$. This normalization
is convenient in the finite proof. A gain with some
positive $c$ implies a gain with some positive coefficient
in \eqref{psi} and conversely, by decreasing coefficients
if necessary.

Let $B=A_{i_1}\cdots A_{i_n}$ be the linear part of an
affine cylinder. For each $d>0$ there is $c>0$, independent
of the radius $R\ge1$, such that the image of the ball
of radius $R$ has a cover of total $H_{s,c}$ cost at most
\begin{equation}\label{cover-bill}
                   C(R,c)V_s(B)\exp(d\,\omega(n)).
\end{equation}
Conversely for any prescribed $c>0$ one may take $d$
sufficiently large. To see this set
$A=\ln\|U_r(B)\|$, $A'=\ln\|U_{r+1}(B)\|$.
Since all letters are invertible and the alphabet is
finite, $A-A'\le Dn$ for some $D\ge1$. Apply
Lemma~\ref{adjacent} with $M_j=R^j\|U_j(B)\|$ and put
$x=\ln N+r\ln(2h)$ and $y=-\ln(2h)$. For a common
constant $L_R$,
\[
                 x\le L_R+A,\qquad x-y\le L_R+A'.
\]
We claim
\[
         x-ty+c\,\omega(y)\le
         L_R+(1-t)A+tA'+d\,\omega(n)+O(1)
                  \quad\text{if }d=c(2D+1).
\]
For $y\le2Dn$ interpolate and use
$\omega(2Dn)\le(2D+1)\omega(n)+O(1)$, immediate
from the ratio at infinity. For $y>2Dn$ use only the
first bound. The difference $ty-t(A-A')$ exceeds $ty/2$,
which absorbs $c\,\omega(y)$ up to a constant. Exponentiation
gives \eqref{cover-bill}. This argument needs no lower
bound on the mesh furnished by the covering lemma.

\section{A carrier on the space of marks and points}\label{observed}

We give a construction that uses only finite trees and the
stationarity equation. Let $v(i)$ be the mark attached to
a letter $i$ and write
\[
    \rho_i=\frac{p_i}{\sum_{l:v(l)=v(i)}p_l},\qquad
    h_v=-\sum_i p_i\ln\rho_i,\qquad
    \rho_w=\prod_{l=1}^{|w|}\rho_{i_l}.
\]
Use $\chi_j=\inf_{n\ge1}n^{-1}\E\ln\|U_j(B_{W_n})\|$
in cylinder order and put
$\gamma=(1-t)\chi_r+t\chi_{r+1}+h_v$.
In Euclidean space $\chi_{j+1}-\chi_j$ is the almost
sure exponential rate of $\sigma_{j+1}$, by
Lemma~\ref{exact-volume} and Theorem~\ref{finite-multi}
applied to the two pullbacks. Pullback reverses products,
so this uses the original ordering of the sequence.

\begin{thm}\label{finite-carrier}
Assume $\gamma<0$, or $\gamma=0$ with
$V_s(B_w)<\rho_w$ for a word $w$. There is $c>0$
with the following property for all translations $b_i$.
Let $\nu$ be any stationary probability on pairs of
mark sequences and points for the maps
\[
       (\alpha,x)\longmapsto (v(i)\alpha,A_i x+b_i)
\]
chosen with probabilities $p_i$. Here $v(i)\alpha$
prepends one mark. There is a countable family of measurable
sets whose union has full $\nu$-measure, each having
compact sections of zero $\HH^{H_{s,c}}$ measure at
\emph{every} mark sequence. The conditional probabilities
are carried on those unions of sections almost everywhere.
When $\gamma<0$ any $c>0$ works.
\end{thm}
\begin{proof}
For the cost $g(w)=\ln V_s(B_w)-\ln\rho_w$ the last
summand is an additive one-letter cost. By
Theorem~\ref{finite-multi}, for some $d>0$, almost surely
$g(W_n)+d\,\omega(n)$ is unbounded below. Below the
threshold this holds for every $d>0$ by the linear
rate. Choose $c$ as in \eqref{cover-bill}.

Given $\eps,M>0$, choose $R\ge1$ so that the point
marginal gives mass at most $\eps/2$ to the complement
of the closed ball of radius $R$. Stop at the first
prefix satisfying
\[
               g(w)+d\,\omega(|w|)\le\ln M-\ln C(R,c),
\]
with a finite cutoff at which the missed probability is
less than $\eps/2$. For each successful leaf retain the
product of its visible cylinder with the affine image of
that closed ball. Their finite union $S$ is measurable and
has compact sections. Expanding the stationarity equation
to these leaves gives $\nu(S^c)\le\eps$. Indeed ignored
leaves cost their original probability, and successful
leaves charge the same marginal tail bound times their
original probability.

Now fix \emph{any} mark sequence. Each compatible leaf
costs at most $M\rho_w$ by \eqref{cover-bill}. Their
$\rho_w$ sum to at most one. At each node the sum of
$\rho_i$ over children with the prescribed mark is at most
one, and stopped paths are prefix-free. Thus every
section of $S$ has a cover of cost at most $M$.
The two calculations use different weights.

Intersect a sequence of these sets with summable errors
of total at most $\eps$ and $M\downarrow0$. Every section
remains compact and has zero gauge measure, since
$H_{s,c}(h)\ge h^s$ forces the meshes to zero.
A countable union as $\eps\downarrow0$ gives the
assertion. Disintegration gives the last measure statement.
\end{proof}

Constant marks give all stationary point laws. For the
actual independent series, negative top rate suffices:
the linear cylinders decay exponentially almost surely by
the rate calculation above, and the translations form a
bounded family. Splitting at the first letter yields joint
stationarity with the whole observed sequence. This also
covers individual expanding letters.

\subsection{Observations at the boundary coefficient}

Let a source be carried on an $H_{ad,C}$-null set with
$0<a\le1$, $d,C>0$. Suppose on each of countably many
pieces covering a set of full measure that the image of
the part of any set of small diameter $r$ has diameter
at most
\begin{equation}\label{modulus}
             K r^a\exp(u\,\omega(-\ln r)),
                  \qquad u\ge0 .
\end{equation}
The constant $K\ge1$ may depend on the piece. For every
$c>0$ with $du+c\sqrt a\le C$ the image is carried on an
$H_{d,c}$-null set. In particular the assertion holds at
$c=C/\sqrt a$ for piecewise H\"older maps of exponent $a$.
We assume measurability of the map when taking image laws.

Indeed $\omega(ax)\le\sqrt a\,\omega(x)$ for $x\ge0$.
For each $\delta>0$ there is $B_\delta$ with
\[
      \omega(x+h)\le\omega(x)+\delta h+B_\delta
                                      \quad (x,h\ge0).
\]
For large $x$ use the eventual decrease of $\omega(x)/x$
to zero. On a bounded interval use sublinearity. With
$x=-\ln r$, let $y$ be the negative log of the positive
image diameter. Then $y\ge ax-u\omega(x)-\ln K$.
For $y\le ax$ use monotonicity of $\omega$, and for
$y>ax$ use the last estimate with $\delta=d/c$.
In both cases
\[
             -dy+c\omega(y)\le-adx+C\omega(x)+O_K(1).
\]
Sum over a cover of the source, intersecting each
member with the given piece. The mesh tends to zero by
\eqref{modulus}. Countable subadditivity gives the result.
In the conditional version, for almost every mark sequence
the exceptional source set can be fixed before choosing
the observation.

\subsection{Scope of the formal proof}

The \suppfile{formal/README.md}{Lean development}
for the word test starts with finite
positive letter probabilities. In the notation of
\eqref{cost}, \code{joint\_excursions} proves the word
criterion for a positive iterated logarithm gain and
\code{joint\_window} proves the uniform rate on intervals.
\code{Control.window} gives \eqref{moderate-word}.
The older finite proof, including Theorem~\ref{lean-end},
is retained independently.

The geometric part proves the pullback identity
(\code{euclidean\_volume}), identifies the rates of
individual singular values (\code{singular\_window}) and
uses a common net (\code{adjacent\_cover}). The entries
\code{SingularSavings.carrier} and \code{visible\_series}
use singular values directly. The latter runs from the
negative top rate and the marked test to a joint carrier
and the conditional probabilities of the affine series.
The intermediate theorem \code{ObservedSavings.common}
uses the stationarity equation alone. Theorems
\code{modulus\_parts} and \code{conditional\_observation}
treat the gauge transfer and conditional H\"older readings.

The extension \code{zero\_growth\_criterion} proves the
four-way sign criterion of Theorem~\ref{one}, using the
complexification for the spectral radius. The first
condition is expressed directly as a negative normalized
lower limit. The theorem \code{recurrent\_unit\_iff} treats
the single-action return test in Corollary~\ref{cross}.
The common power and the finite simultaneous spectral
criterion are in \code{joint\_spectral\_eventually} and
\code{joint\_spectral\_excursions}.

For general iid laws, the entries
\suppfile{formal/SharpContracting.lean}{\code{one\_contracting\_word}}
and \suppfile{formal/SharpSimultaneous.lean}{\code{simultaneous\_test}}
give the two tests of Section~1. They take the exponents
as growth limits. The finite quotient, the simultaneous
flags, the common probability space, the active convex
hull and the agreement of the constants for the two
orders are part of the proof. The one-action inputs are
listed in \suppfile{formal/SharpLiterature.lean}{\code{References}}.
They include the proximal reduction, stationary directions
and centering in \cite[\S4]{BQ}, and the fixed-hyperplane
estimate in \cite[Corollary~1.5, (9)]{Peneau}. The path argument uses
the forward strong approximation of
\cite[Corollary~2.6]{Cuny} and the Gaussian functional
law of the iterated logarithm
(see \cite[(2.1)--(2.2)]{EK}) as explicit inputs.
It gives another route to \eqref{straight}.

For marked letters,
\suppfile{formal/EuclideanPoints.lean}{\code{singular\_points}}
and \suppfile{formal/EuclideanFlags.lean}{\code{singular\_flags}}
start with the original pair law and Euclidean operators.
They use the usual Lyapunov and stationary-line facts
and the single-step centering described in
Section~\ref{fluct}, together with the two path
principles above. For flags one supplies the limiting
flag, its one-step equivariance and transversality, and
local Lipschitz control of the smooth charts.
The \suppfile{formal/SpectralJoint.lean}{joint martingale}
and the measurable choice of singular frames are
constructed in the companion. The formal separation
argument uses the second proof in Section~\ref{fluct},
with the scalar consequence of \cite[Theorem~5.2]{BS}
specified in \suppfile{formal/ReductiveLaw.lean}{\code{ReductiveInput}}.
The covering argument uses the first successful prefix
at each accuracy, as in Section~\ref{covers}.

Section~\ref{returns} uses a separate formalization.
In the namespace \code{Renewal},
\code{Blocks.separator} and \code{Blocks.separator\_clock}
give the entropy rate and the finite comparison.
The general semigroup result
\suppfile{formal/RenewalSemigroup.lean}{\code{Window.semigroup}}
includes the supremum formula, the equality criterion and
both bounds in \eqref{sliding}. The fixed-block bound is in
\code{Window.fixed\_block} for injective actions. The sharpness
construction and the two-run formula are paper arguments.

For the rational maps of Section~\ref{dust},
\suppfile{formal/CantorGauges.lean}{\code{fixed\_gauges}}
gives a common source carrier, checks the linear hypotheses
and proves the uniform interval and boundary estimates for
distances without a dimension input. The exact dimension
argument invokes the critical case of
\cite[Theorem~1.1]{BKK}, explicitly isolated as
\code{ExternalAtCriticality}. The formal transfer to
nonlinear readings uses small balls in place of the entropy
argument below. The perturbation result
\suppfile{formal/NearbyStable.lean}{\code{stable}}
uses both linear maps and both translations in their
original coordinates. It includes the analytic and
smooth nonflat readings and the uniform polynomial and
distance estimates. Here too the exact dimension
assertions use the stated projection theorem.

The cited external theorems are parameters of the
indicated implications. We do not claim a formalization
of those theorems. The pressure expansions, the
determinant classification and the final finite-smoothness
extension have paper proofs. The
\suppfile{formal/Concordance.md}{proof guide}
records other differences between the arguments.
We resume binary logarithms.

\addtocontents{toc}{\protect\routehead{Flags, overlaps and distance laws}}
\section{Critical costs for flags and points}\label{main}

For a flag the small quantities are ratios of singular
values. Several different ratios can have the same
exponential rate, and their order can change along a
single trajectory. It is therefore useful to know not
only that a common fluctuation occurs, but also which
linear relations it can satisfy with a sum over letters.
Here we prove the needed separation directly by perturbing
minors. This also gives a second verification of the sign
of the affine fluctuation under the density assumption
below, without a reductive-group limit theorem.

For similarities, Bhouri and Heurteaux
\cite[Theorem~3.1]{BH} treat nondegenerate fluctuations
under the open set condition, with comparisons on both
sides of a critical Hausdorff gauge. We prove the
singularity side for both types of outputs below.
No separation of the cylinders is assumed.

Use the independent marked letters, atom information
$I=-\log p_M(g)$, entropy $h$, moment assumption
\eqref{assume} and forward product of
Section~\ref{affine-test}. Fix $d\ge2$. Assume that the
positive-determinant words from the support of the
unconditional matrix law, normalized to determinant one,
are Zariski dense in $\SL_d(\R)$. Write
$G_n=A_1\cdots A_n$ and $\lambda_1>\cdots>\lambda_d$
for the Lyapunov exponents. We consider two outputs $Y$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{flags} Fix a nonempty subset $K\subseteq\{1,\ldots,d-1\}$.
Take the limiting left singular spaces of $G_n$ of the
dimensions in $K$, with any smooth Riemannian metric
on the corresponding partial flag manifold. Use one cost
\[
    \lambda_i-\lambda_j \quad
          \text{for each }i<j\text{ with }i\le k<j
                       \text{ for some }k\in K .
\]
Multiple cuts between $i$ and $j$ count only once.
For projective steps one can use any chosen representatives
satisfying \eqref{assume}.
\item\label{points} Assume $\lambda_1<0$ and use the affine
steps $f_i(x)=A_i x+b_i$ determined by the pairs,
with $\E\log(1+\|b\|)<\infty$. Take the limit of
$f_1\cdots f_n(0)$. Use the $d$ costs $-\lambda_i$.
\end{enumerate}
Let $v_1\le\cdots\le v_m$ be the applicable list in
increasing order. In both cases $m$ is the ambient dimension.
Suppose
\begin{equation}\label{range}
     0<h\le\sum_{i=1}^m v_i .
\end{equation}
Define $D$ by paying $h$ for consecutive costs, with
linear interpolation. Thus $q=\lceil D\rceil$ and
\[
   0<D\le m,\qquad h=\sum_{i<q}v_i+(D-q+1)v_q .
\]
Write $\psi_c=\psi_{D,c}$ for the gauge in \eqref{psi}.

\begin{thm}\label{singular}
In case~\ref{flags}, or in case~\ref{points} with $D<d$,
there exists $c>0$ such that for almost every sequence
of marks the conditional distribution of $Y$ is carried by
a Borel set of zero $\HH^{\psi_c}$ measure.
The conclusion also holds for $D=d$ in case~\ref{points}
unless
\begin{equation}\label{balance}
                      p_M(g)=|\det A|\quad\text{almost surely}.
\end{equation}
In particular in case~\ref{flags} at equality in
\eqref{range} the law is singular with respect to
smooth volume, conditionally on almost every environment.
\end{thm}

The carrying set can depend on the marks. This assertion
about a measure does not give a zero-measure result for
its topological support. Also $D$ is defined by the
entropy of the displayed alphabet. No dimension equality
is needed for the theorem. If $D$ exceeds the actual
Hausdorff dimension of the law the conclusion follows
already from that strict inequality.

For constant marks, distinct products at each fixed length
preserve the full letter entropy at every finite time.
The information retained by a limiting object is a separate
question, studied in Section~\ref{switch}. In the presence
of exact overlaps one cannot simply substitute the asymptotic
entropy for $h$ in Theorem~\ref{singular}. Section~\ref{returns}
gives a criterion for doing so by a change of alphabet.

\section{Separating a matrix fluctuation from a letter sum}\label{fluct}

Write $a(G)=(\log\sigma_i(G))_{i=1}^d$ for the ordered
log singular values. We need their fluctuations jointly
with a real variable of the step. In particular the
step probabilities may depend arbitrarily on the matrix.

\begin{lem}\label{separate}
There are stationary ergodic square-integrable vector
martingale differences $Z_l$ on the two-sided sequence
of pairs such that almost surely
\begin{equation}\label{approx}
          a(G_n)-n\lambda=\sum_{l=1}^n Z_l+O(1)
\end{equation}
with a path-dependent bound. Their coordinate sum equals
the centered log absolute determinant of the corresponding
letter. If $B_l$ is any centered square-integrable
function of pair $l$, the same at every time, and
\[
                       u\cdot Z_l+B_l=0
                 \quad\text{almost surely},
\]
then $u$ is a multiple of $(1,\ldots,1)$.
\end{lem}

\begin{proof}
We recall the random matrix inputs, as in
\cite[\S1.1]{LL} and \cite[\S4]{BQ}. Zariski density
as in Section~\ref{main} implies strong irreducibility
and proximality in every proper exterior power and
for the transposes. In particular the spectrum is simple.
The leading left singular spaces of forward products
converge almost surely to the stationary flag, whose
exterior lines give zero mass to projective hyperplanes.
These statements for either sign of determinant follow
also by using first returns to positive sign. The products
over these returns generate the positive words, after
normalization. The return lengths have geometric tails,
and the second logarithmic moment persists. Indeed the
$L^2$ norm of the log norm bound for letter $i$ times the
indicator that the return has not occurred before $i$
is at most $C\pr(T\ge i)^{1/2}$ by independence.
For convergence along the full sequence one may use the
multiplicative ergodic theorem for the transposed
products, taking the orthogonal complement of the slow
subspace in each exterior power.

For $1\le i<d$ take the stationary exterior line of
the transpose walk obtained from the strict past.
Denote it just before time $l$ by $x_{i,l-1}$, updated
to $x_{i,l}$ by $\bigwedge^i A_l^{\mathsf T}$.
The log norm increment on a unit representative of
$x_{i,l-1}$, plus
\[
                b_i(x_{i,l})-b_i(x_{i,l-1})
\]
for a continuous function $b_i$, has constant conditional
mean by Benoist and Quint \cite[Proposition~4.9]{BQ}.
Apply their result to the original one-step law in
this representation. Its second logarithmic moment
follows from \eqref{assume}. The mean is the top
exponent in degree $i$.

In fact the sum of the uncorrected increments differs
from $\log\|\bigwedge^i G_n\|$ by a bounded amount
along almost every path. The ratio of the norm on the
initial line to the operator norm for the transposed
product is at most one, and at least the absolute
pairing of the initial unit vector with the leading
left singular vector of $\bigwedge^i G_n$. The latter
pairing in absolute value has a nonzero limit by
independence and nonconcentration. This argument also
identifies the constant mean by the ergodic theorem.
For $i=d$ use the log absolute determinant directly.
Subtract means and difference consecutive degrees,
starting with zero in degree zero. This gives the
claimed $Z_l$, stationary and ergodic since we used
a factor of the two-sided Bernoulli shift. All
martingale differences here use the filtration of
the pairs through the current time.

Suppose now there is the relation in the lemma. Put
$\beta_i=u_i-u_{i+1}$ for $i<d$ and absorb the determinant
term and all constants into an additive real coordinate
$z$ of a letter. The relation says that the sum of
the corrected log increments in proper degrees with
coefficients $\beta_i$, plus $z$, vanishes. By continuity
it holds on the product of the stationary support and
the support of $(A,z)$, since the past is independent
of the letter. The latter support may have several
different values of $z$ above the same matrix.
Use words in this support and add the $z$'s. The
matrix projections are dense in the original support
at the letter level, which suffices for the same
Zariski density.

Call $G$ regular if its eigenvalues $\gamma_i$ are real
with strictly decreasing absolute values in the indicated
order. For a regular word the attracting exterior lines
of its transpose belong jointly to the stationary support.
Indeed this support is forward invariant for each letter,
and contains a point avoiding all the repelling hyperplanes.
Apply the letters in order and iterate. At the attracting
lines the corrections telescope to give
\begin{equation}\label{periodic}
    \sum_{i<d}\beta_i\log|\gamma_1(G)\cdots\gamma_i(G)|
                         +z(G)=0 .
\end{equation}
Here $z(G)$ always refers to the chosen word.

For clarity, a regular word exists simultaneously in all
degrees. Choose products with consecutive singular value
ratios tending to infinity, and pass to a subsequence
with converging left and right singular bases. In each
proper exterior power the matrices divided by the operator
norm tend to rank one. Multiply on the right by a single
word making all limiting traces nonzero. This is possible
by Zariski density, since each condition excludes a
proper minor equation up to changes of basis and scalar.
The resulting products are eventually proximal in all
those powers, which gives regularity.

Fix such a $G$ and use its real eigenbasis. Write
$\Delta_i(H)$ for a leading principal minor. For a word
$H$ with all these minors nonzero, $G^n H$ is eventually
regular, and in degree $i$ the ratio of its spectral radius
to $|\gamma_1(G)\cdots\gamma_i(G)|^n$ tends to
$|\Delta_i(H)|$. This follows by the same rank-one limit.
Subtracting $n$ copies of \eqref{periodic} gives
\begin{equation}\label{minor}
                  \sum_{i<d}\beta_i\log|\Delta_i(H)|+z(H)=0 .
\end{equation}

Let $H,K'$ be two such words. In \eqref{minor} for
$HG^{2n}K'$ subtract the identities for the three factors.
With $P_i=\{1,\ldots,i\}$, $R_i=P_{i-1}\cup\{i+1\}$
and $\rho_i=|\gamma_{i+1}(G)/\gamma_i(G)|$, the
Cauchy--Binet formula gives
\[
 \frac{\Delta_i(HG^{2n}K')}
      {\Delta_i(H)\Delta_i(G)^{2n}\Delta_i(K')}
   =1+\rho_i^{2n}
        \left(\frac{\det H_{P_i,R_i}\det K'_{R_i,P_i}}
                         {\Delta_i(H)\Delta_i(K')}+o(1)\right).
\]
In particular the equation applies for large $n$.
If any $\beta_i\ne0$, divide the subtracted identity by
the largest $\rho_i^{2n}$ among those indices, and pass to
the limit. The sum of the displayed rational coefficients
weighted by $\beta_i$ over the maximizing indices is zero.
This identity is invariant under scalar multiplication
of either matrix, so it holds for all pairs in $\SL_d$
on the open set of nonzero leading minors. For any
maximizing $i$, take $H=I_d+E_{i,i+1}$ and $K'=I_d+E_{i+1,i}$.
Only coefficient $i$ survives, with value one.
This contradiction proves the lemma.
\end{proof}

\paragraph{A second proof of the separation step.}
We give the alternative used in the formalization.
It proves a slightly stronger statement about prediction
by additive statistics. Suppose that for a square-integrable
real function $b$ of a marked letter and $u\in\R^d$,
\[
    u\cdot a(G_n)-\sum_{j=1}^n b_j=O(1)
                  \qquad\text{almost surely}.
\]
Then $u$ is constant across the coordinates. The implication
in Lemma~\ref{separate} follows by taking
$b_j=u\cdot\lambda-B_j$. No centering condition is needed
on the proposed predictor $b$.

Put $s(A)=d^{-1}\log|\det A|$ and record the letter
$(A,z)$, where $z=(\sum_i u_i)s(A)-b$. Read independent
successive excursions to positive determinant, starting
with positive sign. For each excursion record
\[
      \left(|\det G|^{-1/d}G,\ \sum z\right)
               \in \SL_d(\R)\times\R ,
\]
where $G$ is its product. Use the second coordinate as
the logarithm of a positive scalar. The return law has
finite second moment by the estimate at the start of
the proof above, including the absolute values of the
additional coordinates in the one-step bound.

The projection of the support semigroup of this law is
Zariski dense in $\SL_d(\R)$. Indeed, any nonempty
positive word in the joint support splits at its visits
to positive sign. Each primitive piece is in the support
of the return observation after normalization, by continuity
on its open sign itinerary. To pass back to the matrix
marginal, approximate a prescribed support word in arbitrary
open cylinders with this same itinerary. These cylinders
have positive probability, so they contain projections
of joint support words. We do not need to lift each
matrix support point exactly.

The Zariski closure of the support semigroup is a group
\cite[Remark~4.12]{BQ}. It contains
$\SL_d(\R)\times\{0\}$ in logarithmic notation.
Indeed, commutators erase the second coordinate. Extend
the first-coordinate commutator identity separately in the
two variables using density and the polynomial inverse
on $\SL_d$. Now use perfectness. If the central projection
is nontrivial, the powers of one nonidentity positive scalar
are Zariski dense in the scalar factor. Thus the connected
group to use is either $\SL_d(\R)$ or its product with
the positive scalars.

Apply the reductive Cartan central limit theorem as stated
in \cite[Theorem~5.2]{BS}. The limiting Gaussian support
contains the trace-zero Cartan subspace of the derived
group. At return times our bounded difference is precisely
the functional $(x,t)\mapsto u\cdot x+t$ of the Cartan
projection. Boundedness forces its drift per excursion
to vanish. After division by the square root of the
number of excursions its law therefore tends to the
point mass at zero. For $u_i\ne u_j$ this contradicts
the support assertion, by testing on $e_i-e_j$.

\section{The fluctuation when costs tie}\label{ties}

Each cost in Section~\ref{main} is a linear form in
$\lambda$. Apply the same forms to $a(G_n)$ and sort
again, obtaining $v_1(n)\le\cdots\le v_m(n)$.
The relevant sum is
\[
      C_D(n)=\sum_{i<q}v_i(n)+(D-q+1)v_q(n).
\]
It is the minimum of a finite list of linear forms
$\ell(a(G_n))$. To make the list, assign coefficients
$1,\ldots,1,D-q+1,0,\ldots,0$ in every order to the
costs. Keep as active forms those satisfying
$\ell(\lambda)=h$. The other forms eventually cannot
attain the minimum by the law of large numbers.

For each active form put
\[
    U_\ell=\ell(Z_1)-(I_1-h),\qquad
    \kappa=\min\{\|U\|_2:U\in\operatorname{conv}
                               \{U_\ell:\ell\text{ active}\}\}.
\]
These are functions on the two-sided sequence. The
martingale differences in Lemma~\ref{separate} can
be calculated from the centering functions there.
Write $S_n=\sum_{l=1}^n I_l$.

\begin{prop}\label{lil}
Almost surely
\begin{equation}\label{exactlil}
       \limsup_{n\to\infty}\frac{C_D(n)-S_n}{L(n)}
                       =\kappa .
\end{equation}
The constant is positive in all the cases of
Theorem~\ref{singular}. It vanishes in the exceptional
case~\eqref{balance} at $D=d$.
\end{prop}

\begin{proof}
If a convex combination vanishes in $L^2$, its linear
form must be proportional to the trace form
$a\mapsto\sum a_i$ by Lemma~\ref{separate}. For flags
the coefficients sum to zero, while the value at
$\lambda$ is $h>0$, which excludes this. For points
the mean costs are strictly increasing, and the unique
active form is not proportional to the trace for $D<d$.
For $D=d$ it is minus the trace, giving exactly
\eqref{balance}. Then $C_D(n)=S_n$ almost surely.

Let $U_*$ be a minimizer and assume $\kappa>0$.
For any fixed linear combination $V$ of the $U_\ell$,
Stout's law of the iterated logarithm for stationary
ergodic martingale differences \cite{Stout} gives
\[
           \limsup_n \frac{T_n(V)}{L(n)}=\|V\|_2
\]
almost surely, where $T_n$ denotes summation over
shifts $0,\ldots,n-1$. This includes $V=0$.
By \eqref{approx}, $C_D(n)-S_n$ differs eventually
from the minimum of $T_n(U_\ell)$ by $O(1)$.
The convex combination $U_*$ gives the upper bound.

Along a subsequence attaining the upper limit for
$U_*$, use also the upper bounds for $U_*-tU_\ell$
with positive rational $t$. On that subsequence
\[
     \liminf \frac{T_n(U_\ell)}{L(n)}
           \ge\frac{\kappa-\|U_*-tU_\ell\|_2}{t}.
\]
Let $t$ decrease to zero. The right side tends to
$\ip{U_*}{U_\ell}/\kappa\ge\kappa$ by minimality along
the segment from $U_*$ to $U_\ell$. This works for
the entire finite list on the same subsequence. It
proves \eqref{exactlil}, including ties at the last
paid cost.
\end{proof}

\section{Covers at selected prefixes}\label{covers}

\begin{proof}[Proof of Theorem~\ref{singular}]
We prove the assertion for every
\begin{equation}\label{allowed}
                         0<c<\kappa/\sqrt{v_q}.
\end{equation}
Write $x_n=v_q(n)$. Since $x_n/n\to v_q>0$, we have
$L(x_n)/L(n)\to\sqrt{v_q}$. Hence by
Proposition~\ref{lil}, for every fixed $H$,
\begin{equation}\label{good}
            C_D(n)-S_n> H + cL(x_n)
\end{equation}
infinitely often almost surely, even if we require $x_n$
to exceed any prescribed threshold. These are prefix tests.
We shall pay for just the first success at each accuracy.

For the flag case, choose the singular bases of $G_n$
measurably from
the prefix, using Gram--Schmidt on projections of the
coordinate basis in case of ties. The output is the
prefix applied to the tail output almost surely for
every $n$. For flags, in each relevant exterior power
the tail products divided by their norms approach
the rank-one locus, with leading left lines approaching
the tail lines. Left multiplication by a fixed invertible
matrix sends those limiting lines to the new leading
left lines, as is seen on any converging subsequence.
We restrict the possible tail outputs to a bounded
region of size $K_0\ge1$ as described below. Their
images through the prefix are contained in a uniformly
Lipschitz image of a box with sides
\begin{equation}\label{box}
                         2K_0\,2^{-v_i(n)} .
\end{equation}
For points restrict the tail point to the ball of
radius $K_0$. In the flag case use the right singular
basis to express the tail partial flag by a lower
block unitriangular matrix. The blocks are separated
by the cuts in $K$. This chart is defined when projection
of each chosen plane onto the corresponding first
coordinates is invertible, by block elimination.
Take all entries below the diagonal blocks of modulus
at most $K_0$. In the left singular basis the new
entries are the old ones multiplied by
$\sigma_j(G_n)/\sigma_i(G_n)$ in row $j$, column $i$.
This follows by conjugation by the diagonal singular
matrix. The map back to the flag manifold is smooth
on the whole coordinate space, with bounded derivative
on the fixed box. Orthogonal changes of frame have
bounded derivatives uniformly by compactness.

For either output the unconditional tail probability
outside the allowed region tends to zero as $K_0$
increases, uniformly over prefixes. For flags this follows
from compactness of the frames, continuity on the open
cell and zero probability of its complement in any
fixed frame. Indeed on a converging sequence of frames
the coordinates converge almost surely to finite values.
For a fixed $K_0$ let $\delta_{K_0}$ be the supremum
of these failure probabilities. To see how much to charge
to a prefix, fix the marks and a word and put $r=2^{-x_n}$.
Subdivide \eqref{box} so that the images of the small
boxes have diameter at most $r$. The number of pieces
is bounded, with $C(K_0)\ge 1$, by
\[
  C(K_0)\prod_i 2^{(x_n-v_i(n))_+}
        = C(K_0) 2^{D x_n-C_D(n)}.
\]
The identity also holds at ties, since a side equal to the
cutoff contributes a factor of one. Thus the total cost for
this word is at most
\[
             C(K_0) 2^{-C_D(n)+cL(x_n)}
\]
whenever $r$ is small enough for \eqref{psi}.

For each integer $j\ge 1$, take the first prefix satisfying
\eqref{good} with $H=\log C(K_0)+j$ and $x_n\ge j+x_0$,
where $x_0$ fixes the small-radius range. This is an almost
surely finite stopping time for the pairs. On the event that
it equals $n$, the future pairs still have their original law.
Consequently the probability that the tail fails the chart
test at this stop is at most $\delta_{K_0}$, summed over
all $n$. By Fatou's lemma the probability of failure for
all sufficiently large $j$ is at most $\delta_{K_0}$.
As $\delta_{K_0}\to0$, almost surely some integer $K_0$
gives infinitely many successes. No independence across
the stops is needed. Disintegrate over the marks at this point.

For each such environment and fixed $K_0,j$, the selected
words of \emph{all} lengths form an antichain. Each costs
at most $2^{-j}2^{-S_n}$, and $2^{-S_n}$ is its conditional
probability. Their sum of costs is therefore at most $2^{-j}$.
Summing over $j\ge J$ and letting $J$ tend to infinity
gives a $\HH^{\psi_c}$-null limsup. Take a Borel hull
and then the union over integer $K_0$. This proves the claim.

\end{proof}

In the affine case $C_D(n)=-\log\varphi^D(G_n)$, so
the constant in \eqref{exactlil} agrees with the one
in \eqref{constant}. In both cases this value is exact for the cost
of a prefix. We make no assertion of a converse to
\eqref{allowed} for the measure. Many cylinders could
meet a single small ball.

\section{Three singular thresholds and recovery}\label{switch}

We locate three critical parameters at which the respective
laws are singular. We then give a separate information test
for full dimension and recovery.
In dimension three take
\begin{equation}\label{example}
 A=\diag(1,5/6,75/101),\quad
 B=A+\frac{1}{1000001}
  (5,1,1)^{\mathsf T}(1,5,5),
\end{equation}
choosing $B$ with probability $p$ and $A$ otherwise.
Consider $0<p\le 1/2$. Write $U\subset V$ for the limiting
line and plane. Set
\[
 u=\lambda_1-\lambda_2,\quad v=\lambda_2-\lambda_3,\quad
 P=u+2v,\quad J=2u+v,\quad T=2(u+v),
\]
all depending on $p$. The three thresholds are defined
by the intersections of the binary entropy $H(p)$ with
$P,J,T$, respectively.

\begin{prop}\label{phase}
There is exactly one intersection in each case, with
\[
 \begin{array}{c@{\qquad}c@{\quad}c}
  H(p_P)=P(p_P)& 0.144440<p_P<0.144441 & \text{plane}\\
  H(p_J)=J(p_J)& 0.185717<p_J<0.185718 & \text{line}\\
  H(p_T)=T(p_T)& 0.282462<p_T<0.282463 & \text{full flag}.
 \end{array}
\]
At its own threshold each law is singular by
Theorem~\ref{singular}.
\end{prop}

\begin{proof}
The normalized powers of $A$ are Zariski dense in the
determinant-one diagonal torus. Indeed $5/6$ and $75/101$
are multiplicatively independent by the primes $101$
and $2$. The diagonal characters are thus separated,
and one uses the Vandermonde determinant. The Zariski
closure of an invertible matrix semigroup is a group
\cite[Remark~4.12]{BQ}. Here it also contains the torus
conjugated by $B$. The Lie algebra contains
$B E_{11}B^{-1}-I_3/3$.
Every off-diagonal entry is nonzero, since the first
column of $B$ and first row of its inverse have no
zeros by the rank-one inverse formula. Conjugation by
the first torus separates every off-diagonal entry,
giving the full Lie algebra. Both determinants are
positive. This proves the required density.

Modulo five, $A$ and $B$ reduce respectively to
$\ve_1\ve_1^{\mathsf T}$ and
$(1,1,1)^{\mathsf T}\ve_1^{\mathsf T}$. Every nonempty
product has the reduction of its first letter. A scalar
of proportionality between two products is rational
and a unit at five by the top left entry. Its reduction
is one. This recovers the first letter and cancellation
works repeatedly. No nonempty product is scalar since
the reduction has rank one. Thus the projective products
are free.

We give bounds for the variation of the exponents.
Use the pair $(D,E)=(A,B)$ at coordinate $i=1$
and $(A^{-1},B^{-1})$ at $i=3$, also allowing transposes.
Write $a=D_{ii}$, $a'$ for the next largest diagonal
entry. Then $a\ge1$, $a-a'>0.14$ and
$\|E-D\|<10^{-4}$, by the rank-one formula. All maps
preserve the cone
\[
 \{t\ve_i+y:t>0,\ y\perp\ve_i,\ \|y\|\le10^{-3}t\}.
\]
Indeed the transverse component is at most
$(10^{-3}a'+1.001\cdot10^{-4})t$, and the axial
component at least $(a-1.001\cdot10^{-4})t$.
For any product the log of its $(i,i)$ entry differs
from the log norm by a bounded amount. To see this,
use the cone for the images of $\ve_i$ and
$\ve_i+10^{-3}\ve_j$ with $j\ne i$ and the dual cone
estimate for the $i$th row. Their axial components are
at most $(1+10^{-6})$ times the $(i,i)$ entry.

Changing one letter alters this log entry by less
than $10^{-3}$. Indeed the ratio is that of
$x^{\mathsf T}E y$ and $x^{\mathsf T}D y$ for two cone
vectors. Normalize both axial components to one.
The denominator is at least $a(1-10^{-6})$,
and the absolute difference is at most
$10^{-4}(1+10^{-6})$. Couple two parameters by the
same uniform random numbers at each step. Dividing by
length and using the law of large numbers proves
a Lipschitz constant $10^{-3}$ for $\lambda_1$ and
$-\lambda_3$. The sum $s$ of the exponents is the
average log determinant, with the same Lipschitz bound.
Consequently
\[
          P=s-3\lambda_3,\quad J=3\lambda_1-s,\quad
          T=2(\lambda_1-\lambda_3)
\]
have Lipschitz constants at most $0.004$.
At zero the values are respectively
\[
  \log\big((5/6)(101/75)^2\big),\qquad
  \log(606/375),\qquad 2\log(101/75).
\]
They lie in $(0.595,0.596),(0.692,0.693),(0.858,0.859)$.
Thus $P<J<T$ throughout, in particular $u>v$.
The entropy derivative is at least one up to $1/3$,
and $H(p)>0.91$ from there to $1/2$. This proves
existence and uniqueness.

For the numerical enclosures, in either cone the
one-step axial multiplier is the diagonal entry for
$D$, and differs from $E_{ii}$ by at most $10^{-7}$
for $E$. Thus
\[
  \left|\lambda_1-p\log B_{11}\right|\le 2p\cdot10^{-7},
 \quad
  \left|-\lambda_3-(1-p)\log(101/75)
                 -p\log (B^{-1})_{33}\right|\le 2p\cdot10^{-7}.
\]
Use the exact $s$ above. Substitution at the six rational
endpoints gives the indicated signs. These checks use
only rational arithmetic after bounding logarithms,
as detailed in the calculation below.

Finally the flag, plane and line use respectively the costs
$(u,v,u+v)$, $(v,u+v)$, $(u,u+v)$ before sorting.
At each intersection Theorem~\ref{singular} applies with
the full ambient budget to the corresponding law.
\end{proof}

For reproducibility, for a positive rational $x$ write
$x=2^k y$, $1\le y\le2$. Use
\[
  \ln y=2\sum_{i=0}^{19}\frac{t^{2i+1}}{2i+1}+R,
  \qquad t=\frac{y-1}{y+1},\qquad
  0\le R\le \frac{2t^{41}}{41(1-t^2)} .
\]
Use the same bounds for $\ln 2$. Evaluating $H(p)$
minus the respective costs at the proposed lower
and upper endpoints, including the two axial errors,
gives values less than $-10^{-7}$ and greater than
$10^{-7}$, respectively. The accompanying
\suppfile{checks/switch.py}{\texttt{switch.py}}
implements the comparisons.

\subsection{What full dimension means at a threshold}

For a limiting flag $W$ let $i$ be the first letter and put
$I_W=I(i;W)$, $H=H(i)$. To say that an observation determines
another means that the latter is almost surely a measurable
function of the former. We first give an unconditional test.

\begin{prop}\label{cap-test}
For $W=V,U,(U,V)$ write $C_W=P,J,T$, respectively.
The law of $W$ is full dimensional if and only if $I_W=C_W$.
At its own threshold this is equivalent to $W$ determining
the entire infinite word. Write $I_{UV}=I_{(U,V)}$.
The plane determines the line if and only if $I_V=I_{UV}$,
and dually for the line. The conditional dimensions are
almost surely
\[
 \dim\law(U\mid V)=\frac{I_{UV}-I_V}{u},
 \qquad
 \dim\law(V\mid U)=\frac{I_{UV}-I_U}{v}.
\]
\end{prop}

\begin{proof}
For the first two assertions we can work in any dimension
with finitely many positive-determinant matrices whose
normalizations generate a Zariski dense subgroup of $\SL_d$.
For a nonempty partial flag $W$, including the full flag,
let $w_1\le\cdots\le w_m$ be its costs in
Section~\ref{main}, $C_W=\sum_l w_l$. Normalization preserves
the gaps. The law given $i$ is the translate of the stationary
law by letter $i$, so $I_W$ is its Furstenberg entropy.
By Ledrappier and Lessa \cite[Corollary~2.5, (8)]{LL}, the
law is exact dimensional and for some $0\le\gamma_l\le1$
\[
 D_W:=\dim\law(W)=\sum_l\gamma_l,\qquad
                    I_W=\sum_l w_l\gamma_l.
\]
Indeed their class $M(d)$ contains the normalized walk by
finite support and Zariski density. Consequently
\begin{equation}\label{flag-deficit}
 w_1(m-D_W)\le C_W-I_W\le w_m(m-D_W).
\end{equation}
At $H=C_W$ the middle expression is the uncertainty
$H(i\mid W)$. In fact, writing $i_1,\ldots,i_n$ for the
first $n$ letters,
\[
            H(i_1,\ldots,i_n\mid W)=n(H-I_W).
\]
Given the previous letters we can invert their action on
$W$, leaving a tail observation with the original law,
independent of the previous letters. The chain rule gives
the equality, and zero uncertainty is equivalent to
recovery of the whole sequence.

For the conditional claims in dimension three, if $I_{UV}=I_V$
then $I(i_1,\ldots,i_n;U\mid V)=0$ for every $n$ by the
same chain rule. Conditional independence extends to the
entire sequence by martingale convergence. Since $U$ is a
function of that sequence, it is a function of $V$ almost
surely. The converse follows by measurability. Thus at zero
gap the conditional law is a point mass. At positive gap
the conditional dimension is the gap divided by $u$, by
Lessa \cite[Lemma~1 and Theorem~2]{Lessa}. Indeed the full
flag has a unique stationary law, hence is ergodic, and
the conditional information for forgetting the line is
$I_{UV}-I_V$. Interchanging the roles of the line and
plane replaces $u$ by $v$.
\end{proof}

\begin{cor}[Conditional phase description]\label{conditional-phase}
Assume, at the parameter being considered, the three
information equalities
\begin{equation}\label{budget-input}
              I_W=\min\{H(p),C_W\}\qquad(W=V,U,(U,V)).
\end{equation}
Then each law is full dimensional at and above its
threshold. The plane determines the line precisely for
$p\le p_P$, and the line determines the plane precisely
for $p\le p_J$. At $p_P$ the full-dimensional plane even
determines the entire word. At $p_J$ both partial flags
have dimension two, the line determines the plane and
$\dim\law(U\mid V)=1-v/u>0$.
\end{cor}
\begin{proof}
Substitute \eqref{budget-input} in Proposition~\ref{cap-test},
using $P<J<T$ and $J-P=u-v$.
\end{proof}

The additional hypotheses \eqref{budget-input} concern the
information retained by the limiting objects. Projective
freeness gives entropy $nH(p)$ for the product at time $n$.
This alone does not identify the information of the limit.
Neither the singularity assertion of Proposition~\ref{phase}
nor the distance example below uses \eqref{budget-input}.

\section{Entropy loss at a separator}\label{returns}

An exact overlap can be absorbed into a new alphabet by
combining different spellings of the same map. Can one
forget the lengths of the spellings? After combining them,
can one use the entropy of one new letter in the covering
argument? We give a criterion for the latter and a sharp
bound for the loss when it fails.

\subsection{Changing the clock}

Take i.i.d.\ letters on a finite alphabet of size $k$, each
acting by a bijection of a set. Let one letter, of probability
$\theta\in(0,1)$, be the separator. Cut just after every
separator, including it in the block. Write $Z_i$ for the
\emph{map} of block $i$, with the masses of all spellings
added. The $Z_i$ are independent copies of a countable random
variable $Z$. Its entropy is finite since the block length has
a geometric tail. Write $P_n$ for the original product at time
$n$, $S_j$ for the position of separator $j$, and
$Q_j=Z_1\cdots Z_j=P_{S_j}$. The rates
\[
 h=\lim_n H(P_n)/n,\qquad h_Z=\lim_j H(Q_j)/j
\]
exist by subadditivity. Here $h$ counts actual products in
the original system. All entropies in this section are in bits.

\begin{prop}\label{clock}
For $n,j\ge1$,
\[
 |H(P_n)-H(Q_j)|\le 2+(1+\log k)
  \left(\left|n-\frac j\theta\right|
                  +\frac{\sqrt{j(1-\theta)}}{\theta}\right).
\]
In particular $h=\theta h_Z$, with no requirement that
the map of a block determine its length.
\end{prop}

The rate identity is a case of the stopping-time entropy
formula of Forghani \cite[Theorem~2.6]{Forghani} for the
countable group generated by the maps. The stopping
rule may use the labels even when their maps coincide.
See also Zhang \cite{Zhang} for the finite-mean formula.
The following comparison takes place at finite times.

\begin{proof}
Record the sign of $S_j-n$ (positive at a tie) and the
word between the two times. Given these data, either
product determines the other by multiplication or
cancellation. Give each signed word of length $l$ reference
mass $1/(4(2k)^l)$. These masses sum to one. By Gibbs'
inequality both conditional entropies are at most
$2+(1+\log k)\E|S_j-n|$. Use the mean $j/\theta$
and variance $j(1-\theta)/\theta^2$ of $S_j$, then take
$j=\lfloor n\theta\rfloor$ and divide by $n$.
\end{proof}

\subsection{A loss at every translate of a collision}

Here $Z$ can have any countable law of finite entropy.
Each letter has an image in a semigroup, and $Q_j$ is
the product of the first $j$ images. Letters may have
identical images. All lists below use only letters of
positive mass. For $1\le r\le j$ put
\[
 d_{j,r}=H(Z_r\mid Z_1,\ldots,Z_{r-1},Q_j),
 \qquad \Delta=H(Z)-h_Z .
\]
Let $H_2$ denote binary entropy.

\begin{thm}\label{collision}
The loss is given by
\begin{equation}\label{local-loss}
 \Delta=\sup_{j\ge1,\ 1\le r\le j} d_{j,r}.
\end{equation}
In particular $h_Z=H(Z)$ if and only if the product map
is injective on lists of each fixed length.
If two distinct $j$-lists of probabilities $a,b$ give the
same product, the charge $\delta=(a+b)H_2(a/(a+b))$ satisfies
\begin{equation}\label{sliding}
 nH(Z)-H(Q_n)\ge (n-j+1)_+\,\delta,\qquad
                       \Delta\ge\delta .
\end{equation}
The bounds are attained for every $j\ge2$, even for
strictly contracting similarities of the line.
\end{thm}

\begin{proof}
By the chain rule $nH(Z)-H(Q_n)=\sum_{i=1}^n d_{n,i}$.
For each $0\le t\le n-j$,
\[
                         d_{n,t+r}\ge d_{j,r}.
\]
Indeed give the letters outside positions $t+1,\ldots,t+j$,
the first $r-1$ inside letters and the product inside.
These data determine all preceding letters and $Q_n$.
The outside letters are independent of the window, so
the remaining conditional entropy at $t+r$ is $d_{j,r}$.
There are $n-j+1$ distinct charged positions. The windows
need not be independent. Divide by $n$ and take the limit.
The reverse inequality follows from the average of the
$d_{n,i}$.

Take $r$ to be the first difference of the colliding lists.
Reveal the entire $j$-list except that the two lists in
question receive a common label. This determines the
preceding letters and $Q_j$ and leaves entropy $\delta$ at
$r$. Thus $d_{j,r}\ge\delta$. If there are no collisions,
each conditional entropy vanishes.

For sharpness, set $s=2j-1$ and use digits $1,\ldots,s$
in base $s+1$. A digit string $w$ acts by
$x\mapsto(x+[w])/(s+1)^{|w|}$, where $[w]$ is its integer
value. Composition concatenates strings. The slope and
translation recover the string. Choose any positive
probabilities on the $2j$ tokens
\[
        (1),\quad (s),\quad (i,i+1)\quad (1\le i<s).
\]
Split a displayed string at every failure of successive
digits to increase by one. No token crosses such a cut.
A run other than $(1,2,\ldots,s)$ has at most one parsing.
Indeed only its endpoints can be singleton tokens, at most
one endpoint is eligible, and parity settles the choice.
A full run has precisely two parsings, each of $j$ tokens,
according as the first or the last digit stands alone.
Let $a,b$ be their probabilities. Thus the first collision
occurs at $j$. Given the string, the choices at its full
runs are conditionally independent with weights proportional
to $a,b$, since they preserve the token count. The expected
number of full runs in $n$ tokens is $(n-j+1)_+(a+b)$,
by counting the two parsings at each starting position.
This gives equality in \eqref{sliding}.
\end{proof}

Even a collision of \emph{unequal} lengths costs entropy
if the merged alphabet has at least two values. For lists
$u,v$ of masses $a,b$ with the same product and $|u|<|v|$,
choose a letter $z$ different from the $(|u|+1)$st letter
of $v$. The lists $uzv$ and $vzu$ differ, have equal length
and give the same product. Hence
$\Delta\ge 2ab\,\pr\{Z=z\}$. If $uv\ne vu$ as lists,
the pair $uv,vu$ already gives $\Delta\ge2ab$.
Thus with at least two letters the criterion is equivalent
to injectivity across all lengths, including the empty
word for monoids. A single idempotent letter explains the
qualification.

For a left cancellative semigroup there is also the familiar
first-letter description of the loss. Put $H_n=H(Q_n)$, $H_0=0$.
Left cancellation gives
\[
       H_n-H_{n-1}=I(Z_1;Q_n)\downarrow h_Z .
\]
Indeed the mutual informations decrease by the Markov
property and their averages tend to $h_Z$. This is the
usual random-walk entropy calculation, as in
\cite[proof of Theorem~12.2]{Tamuz}. In particular, if
$j$ is the first collision length, then for every $k\ge1$
\begin{equation}\label{fixed-block}
  H(Q_k)-k h_Z\ \ge\ \min(k,j-1)\Delta
                       \ \ge\ \min(k,j-1)\delta .
\end{equation}
The left side is nondecreasing and equals $k\Delta$ through
$k=j-1$. The same examples attain equality. If distinct
letters represent distinct elements then $j\ge2$, so
no fixed blocking removes an existing loss completely.

\subsection{A random cut can succeed where every fixed cut fails}

On the line take $A(x)=x/2$, $A'(x)=x/4$ and
$B(x)=(x+1)/2$ with any positive probabilities. There is
a collision $AA'=A'A$. Cut at $B$. A single map now has
spellings of different lengths, for example $A'B=AAB$.
But every merged return map is $x\mapsto(x+1)/2^{m+1}$
for some $m\ge0$. Its binary string is $0^m1$, and every
concatenation parses uniquely by cutting after each one.
Thus $h=\theta H(Z)$ despite \eqref{fixed-block} for the
original alphabet. In contrast, with just $x/2$ and $x/4$
and the second as separator, $H(Z)>0$ but $h=0$, since
there are at most $n+1$ products of length $n$.
See \suppfile{checks/collisions.py}{\texttt{collisions.py}}
for finite checks of the sharp family and the binary code.

\subsection{A quantitative obstruction to full flag dimension}

Return to the general finite flag setting of
\eqref{flag-deficit}. Suppose two different letter words
of the same length have the same projective product and
probabilities $a,b$. Then
\begin{equation}\label{flag-collision}
 m-D_W\ \ge\ \frac{(C_W-H+\delta)_+}{w_m},
 \qquad \delta=(a+b)H_2\!\left(\frac a{a+b}\right).
\end{equation}
In particular the loss of dimension is at least $\delta/w_m$
at the threshold, and persists even above it if $H-C_W<\delta$.
Indeed, given the prefix, the law of $W$ depends only on the
projective product $P_n$ of that prefix. Consequently
$nI_W=I(i_1,\ldots,i_n;W)\le H(P_n)$. Apply the sliding
window argument to the original labels, taking the observed
product in the projective group. Its proof allows different
labels with the same action. Divide by $n$, then use the
upper bound on $C_W-I_W$ in \eqref{flag-deficit}.
For a collision of merged projective return maps replace
$\delta$ in \eqref{flag-collision} by
\[
           H-\theta H(Z)+\theta\delta .
\]
Indeed $I_W\le h=\theta h_Z\le\theta(H(Z)-\delta)$.
The first difference $H-\theta H(Z)$ measures the loss
from merging spellings within a block. It is nonnegative
since the entropy of the entire stopped spelling is
$H/\theta$, by summing the expected information at each
step on the event that the step is reached.

\subsection{Application to the critical gauge}

In the affine setting assume invertible linear parts, negative
top exponent and the density hypothesis of
Theorem~\ref{singular} for the block system.
The affine series limit is unchanged on passing to the
subsequence of completed blocks. The Lyapunov exponents
per block are $\lambda_i/\theta$ by the strong law for
$S_j$. Log norms of the linear parts and their inverses,
logarithms of one plus translation lengths and the
information of a sampled map $Z$ are bounded above by a
constant times its sampled spelling length. For the
information, use the probability of that very spelling.
Thus the required moments hold.

If lists of each fixed number of merged blocks have distinct
products, we may use $h_{\rm aff}=h$ to pay for the original
costs $-\lambda_i$ when
$0<h_{\rm aff}<-\sum_i\lambda_i$. Indeed the block entropy
$H(Z)$ and the block costs are then the original quantities
multiplied by the same factor $1/\theta$.
Theorem~\ref{singular} gives a carrier of zero
$\HH^{\psi_c}$ measure for some $c>0$ at the resulting
budget dimension $D$. If there is a block collision the
one-letter budget per original step exceeds $h_{\rm aff}$
by at least $\theta\delta$. Substitution of the smaller
rate into that argument would require another justification.

\subsection{An example with arbitrarily close distinct maps}
Take a positive diagonal matrix $A$ and the matrix $B$ with all
the diagonal parameters of $A$ and all entries of $B$
jointly algebraically independent over $\mathbb Q$,
both close to $2^{-c}I_d$ with
$1/d<c<1/(d-1)$. Use the four maps
\[
        Ax+t\ve_1,\qquad t\in\{0,1,A_{11},z\},
\]
and the single separator $Bx$ with probability $1/2$.
Take the conditional probabilities of the four maps
positive and sufficiently concentrated at $0$ that
the full letter entropy is less than $-\sum\lambda_i$.
This is possible for sufficiently small neighbourhoods.
Pick $z$ transcendental over the matrix entries, with
$z=\sum_j A_{11}^{n_j}$ for positive integers growing
with $n_{j+1}/n_j\to\infty$. Such sums have uncountably
many values by allowing either of two consecutive
integers at each sufficiently sparse position and
comparing the first difference. They give distinct
same-length maps closer than any exponential along
a subsequence by using the finite truncations.

The matrices are projectively free. For a quick check,
specialize their first two coordinates to the actions
on slopes $t\mapsto t/4$ and $t\mapsto1/2+t/4$, using
identity on the rest. Their images of $[0,1]$ are disjoint
proper subintervals, excluding word identities and hence
also excluding a formal polynomial identity of proportionality.
The matrix word is therefore known. For the four translations
write its digit at time $l$ as
$a_l+A_{11}b_l+z h_l$ with binary indicators, zero at
a separator and outside the word. The exact translation
determines and is determined by the labels
\[
                   (a_l+b_{l-1},h_l),\qquad 1\le l\le n+1.
\]
Indeed $A\ve_1=A_{11}\ve_1$ carries the middle term
forward one place. Separate the terms in $z$ by
transcendence and specialize both matrices formally to
the same scalar indeterminate times the identity.
Its powers read the labels. A separator records the
last carry and sends none to the next block. Thus
the list of complete merged blocks is recovered from
its product, even if the length in original letters is
unknown. This uses freeness across different lengths.
Already two successive $A$ steps have a genuine
coincidence from the carry. Writing $F_t(x)=Ax+t\ve_1$,
we have $F_{A_{11}}F_0=F_0 F_1$.

The block support contains linear parts $B$ and $AB$.
Its normalized Zariski closure contains normalized
$A$ by cancellation, and is the full group by the
diagonal torus argument of Section~\ref{switch} in
dimension $d$, using $E_{11}-I_d/d$.
Since the matrix choices alone give one bit per step,
\[
       -\sum_{i<d}\lambda_i<1\le h_{\rm aff}
                            <-\sum_{i\le d}\lambda_i .
\]
It follows that the law is carried by a set of zero
$\HH^{\psi_c}$ measure for some positive gauge
coefficient, with $D\in(d-1,d)$ computed from
$h_{\rm aff}$. Here the gauge coefficient is unrelated
to the choice of scalar contraction above.

\subsection{An exact formula for a carry relation}

One can account for all the overlapping occurrences of a
particularly simple relation. This also explains the size
of the loss in the example above. For the analogous
relation $10=03$ in the $\{0,1,3\}$ system see the block
substitutions of Roychowdhury and Simon
\cite[Definitions~3.4 and~7.1]{RS}. Here the random
position of the split gives an entropy formula.

\begin{prop}\label{two-runs}
Consider i.i.d.\ letters on a finite alphabet, with
three distinct letters $O,L,R$ of probabilities $p,q,r>0$,
respectively. Suppose their actions satisfy $LO=OR$.
Let $P_n$ be the product at time $n$. Write $H_{\rm raw}$
for letter entropy and $h$ for product entropy rate.
Choose independent geometric variables $X,Y$ with laws
\[
 \pr(X=a)=(1-q)q^a,\qquad \pr(Y=b)=(1-r)r^b
               \quad(a,b\ge0).
\]
The entropy loss satisfies
\[
 H_{\rm raw}-h\ \ge\ p H(X\mid X+Y).
\]
If $LO=OR$ generates all fixed-length relations, equality
holds and for every~$n$
\[
       0\le H(P_n)-nh\le p\,\E[(X+Y)^2] .
\]
\end{prop}

\begin{proof}
At each $O$, mark the entire run of $L$'s immediately to
its left and the entire run of $R$'s immediately to its
right. These intervals, each including its central $O$,
are disjoint, even between consecutive occurrences of $O$.
Replace each $L^a O R^b$ by $O R^{a+b}$. The resulting
word has no $LO$. This is a normal form. The replacement
$LO\leftrightarrow OR$ just moves the split in one marked
interval, leaving its endpoints and all the other intervals
unchanged. Conversely, split every $O R^m$ in the normal
form, taking the full right run, in any of the $m+1$ ways.
This gives exactly its class.

Given the normal form, the splits are independent with
weights proportional to $q^a r^{m-a}$ for $0\le a\le m$.
Let $f(m)$ be the entropy of these weights after normalization.
The normal form determines the product. Thus for a word
of length $n$ the loss is at least
\begin{equation}\label{finite-runs}
   p\sum_{i=1}^n \E f\big(\min(X,i-1)+\min(Y,n-i)\big),
\end{equation}
with equality under the stated generation condition.
Indeed the conditional entropy is a sum of $f(m)$ over
the marked intervals, which can be counted in the raw
word. Given an $O$ at $i$, the two run lengths there are
independent truncated geometric variables. Divide by $n$
and pass to the limit. Indeed $0\le f(m)\le\log(m+1)\le m$.
For fixed $X,Y$, at most $X+Y$ of the $n$ terms differ
from $f(X+Y)$, by at most $X+Y$ each. Thus the difference
between \eqref{finite-runs} and $np H(X\mid X+Y)$ is at
most $p\,\E[(X+Y)^2]$. Subadditivity gives $H(P_n)\ge nh$.
\end{proof}

For our affine example put $O=F_0$, $L=F_{A_{11}}$,
$R=F_1$. Two normal forms with identical labels coincide.
At a first difference, one letter would have to be $O$
and the other $L$, leaving different carries. To agree at
the next label the first word must continue with $R$
and the second with $O$ or $L$. The latter word cannot
use $O$ after $L$ in normal form. Thus the different carries
persist, impossible at a separator or the final carry.
This proves the generation condition, so the formula is
exact for arbitrary positive probabilities. In particular
it is symmetric in the two run parameters. See
\suppfile{checks/runs.py}{\texttt{runs.py}} for an independent
finite check of \eqref{finite-runs} with unequal weights.

\subsection{Four dimensions and two numerical certificates}

Here are all the data needed for a numerical bound, without
having to compute the exponents separately. Take $d=4$,
$c=3/10$ and $\eps=10^{-6}$, require every singular value
of both matrices to lie strictly between $2^{-(c+\eps)}$
and $2^{-(c-\eps)}$, and assign conditional probabilities
$(61,1,1,1)/64$ in the displayed order to the four
$A$-letters. The separator still has probability $1/2$.
Let $H_l$ be the entropy of the labels of $l$ consecutive
$A$-letters, including the final carry. A merged block
determines $l$ by its linear part. Since the law of $l$
is $2^{-l-1}$ with entropy two, the rate is
\[
 h_{\rm aff}=1+\sum_{l\ge1}2^{-l-2}H_l,\qquad
 \sum_{l>M}2^{-l-2}H_l\le (M+2)2^{-M-1}
\]
by $H_l\le2l$. The script
\suppfile{checks/entropy.py}{\texttt{entropy.py}} evaluates
this through $M=72$ by propagating the two likelihoods of
the carry. It gives
\begin{align*}
 1.1661646289908281 &< h_{\rm aff}<1.1661646289908282,\\
          3.88720247 &< D <3.88722839 .
\end{align*}
Indeed each cost is in $(c-\eps,c+\eps)$, so
$h_{\rm aff}/(c+\eps)<D<h_{\rm aff}/(c-\eps)$.
Here $D$ is the budget in the gauge conclusion. Identifying
it with the actual Hausdorff dimension of the law would
require a matching lower bound.

For an independent check write $H_{\rm raw}$ for the
unmerged letter entropy. The two-step collision above has
masses $61/128^2$ each. Its lower bound $122/128^2$ in
\eqref{sliding} accounts for more than $99.7\%$ of the
actual loss
\begin{equation}\label{loss-series}
 H_{\rm raw}-h_{\rm aff}
  =61(127/128)^2\sum_{n\ge2}\frac{n\log n}{128^n}
  =0.00746835857685885\ldots .
\end{equation}

Indeed $X,Y$ in Proposition~\ref{two-runs} now have
parameter $1/128$. Given $X+Y=n-1$ there are $n$ equally
likely splits. The sum has mass $n(127/128)^2/128^{n-1}$
there. Multiplying by $(61/128)\log n$ and summing gives
\eqref{loss-series}. The second script
\suppfile{checks/loss.py}{\texttt{loss.py}} uses the
first fifteen indices and bounds the remaining numerators
by $n^2$, with geometric ratio at most $4/128$.
Both certificates use rational enclosures of logarithms.

\subsection{The balanced endpoint}
In the constant-mark case with finitely many strict
affine contractions, suppose \eqref{balance} holds.
For their compact attractor $K_0$ there is a simple
alternative. If $K_0$ has zero volume, its law is singular.
If it has positive volume, its first-level images have
volumes adding up to exactly that volume. They cover
$K_0$ and are disjoint modulo null sets. Normalized
volume on $K_0$ is therefore stationary, and equals
the law of the affine series by contraction. This
explains the role of \eqref{balance} in the theorem.

\section{A Cantor set with singular laws inside intervals}\label{dust}

Use $A,B$ from \eqref{example} and define
\begin{equation}\label{twoletters}
  f_0(x)=D_0 x,\quad f_1(x)=D_1 x+b,\quad
  D_0=\tfrac35 A,\quad D_1=\tfrac35 B,\quad
  b=(1,1,1)^{\mathsf T}.
\end{equation}
Let $K$ be the attractor and $\mu_p$ the Bernoulli
law assigning probability $p$ to the second map.
There is a unique $0<p_0<1/3$ with
\begin{equation}\label{criticalprob}
             H(p_0)=\log(5/3)-\lambda_1(p_0)
\end{equation}
in the notation of Section~\ref{switch}. Indeed on this
interval $H$ has derivative at least one while the
right side is $0.001$-Lipschitz and within $0.001$
of $\log(5/3)$. Write $\mu=\mu_{p_0}$. The point cost
paid for by this entropy is exactly the first one.

\begin{thm}\label{anyreading}
The two pieces of $K$ are disjoint. For every nonconstant
real analytic $h$ on a connected open neighbourhood of
$K$, the law $h_*\mu$ is exact dimensional of dimension
one, carried by a set of zero length and gives full
mass to the interior of $h(K)$. In fact the null set
can be taken to have zero $\HH^{\psi_c}$ measure with
$D=1$ and a common $c>0$.

More precisely, write $Y=h(K)$, $\Delta=\operatorname{diam} Y$.
There are constants $\delta,\beta,C>0$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $y\in Y$ and $0<r\le\Delta$,
$[y-r,y+r]\cap Y$ contains an interval of length
at least $\delta r$.
\item For $0<\eps<1$,
\[
  \mu\{x:\dist(h(x),\partial Y)\le\eps \Delta\}
                                     \le C\eps^\beta .
\]
\end{enumerate}
The constants may be taken uniform for polynomials of
any given bounded degree. Both conclusions and the
claims about the law hold also for $h(x)=\|x-z\|$
for every $z\in\R^3$, uniformly in $z$.
\end{thm}

In particular $Y$ is the closure of its interior and
its boundary is porous. The two quantitative conclusions
apply to $\mu_p$ for every $0<p<1$, uniformly in $p$
on compact subintervals. For singularity at $p_0$ we can use the finite
Theorem~\ref{finite-carrier} alone. Take constant marks,
$s=1$, $r=0$ and $t=1$. The first pullback rate is
at most the top exponent of the linear parts in
\eqref{twoletters}, by the operator norm bound in
cylinder order. Hence \eqref{criticalprob} gives
$\gamma\le 0$ in natural units. There is already a
strict saving on the single letter $0$, since
\[
        V_1(D_0)\le\|D_0\|=3/5<2/3<1-p_0 .
\]
By stationarity we obtain a single full-measure countable
union of compact sets in $K$ of zero $\HH^{\psi_c}$ measure
for some $c>0$, using the gauge comparison above
Lemma~\ref{cover-bill}. Its image under \emph{every}
Lipschitz reading on $K$ is Borel and null for this
same gauge, since for each fixed $L>0$ the ratio
$\psi_c(Lr)/\psi_c(r)$ stays bounded near zero.
This includes all the readings in the theorem.
The strict one-letter estimate persists under small
perturbations.

We prove the dimension conclusion using
the linear projection theorem of B\'ar\'any,
K\"aenm\"aki and Kolossv\'ary \cite[Theorem~1.1]{BKK}.
The proof of Theorem~\ref{anyreading} uses the matrices
and cone estimates of Section~\ref{switch} but makes no
assumption of the form \eqref{budget-input}.

\subsection{Intervals inside every cylinder}
Let $Q$ be the closed ball of radius five about zero.
Both maps send $Q$ strictly inside itself since
$\|D_i\|<0.601$. All coordinates on $K$ are nonnegative.
The third coordinate has maximum at most
\[
    \frac{1+5\|D_1-D_0\|}{1-45/101}<1.81 .
\]
Hence the two pieces have third coordinate respectively
below $0.81$ and at least one. This proves separation
and in particular $K$ is homeomorphic to the binary
sequence space.

Write $z_*$ for the fixed point of $f_1$. Say a real
$C^1$ function $g$ on a neighbourhood of $Q$ satisfies
the cone condition if, after a possible change of sign,
its gradient throughout $Q$ has positive first coordinate
and transverse norm strictly less than $10^{-3}$ times
that coordinate. The condition passes to $g\circ f_i$
by the estimates of Section~\ref{switch} for the transposes.
For a positive first coordinate we have
\[
          g(0)<g(b)<g(f_0 z_*)<g(z_*).
\]
Indeed $(z_*)_1\ge 5/2$ from the fixed point equation,
so the successive first-coordinate differences are at
least $1/2$, while transverse differences are at most
ten. Integrate along the segments. Consequently
\[
                       g(K)=[g(0),g(z_*)].
\]
To see this, the two analogous intervals for $g\circ f_i$
are contained in the first and cover it. Iterate the
identity. Lengths at level $n$ tend uniformly to zero,
and the endpoints belong to the image. The same argument
places $g(f_0 f_1 K)$ strictly in the interior, with a
positive margin. Reverse endpoints in the negative case.

For a word $w$, put $f_w=f_{w_1}\cdots f_{w_n}$ in
composition order and call $f_wK$ a cylinder. Every
nonconstant analytic $g$ on a connected neighbourhood of
$Q$ has some $g\circ f_w$ satisfying the cone condition.
\paragraph{A first-order test, including at resonances.}
Here $(\rho_1,\rho_2,\rho_3)=(3/5,1/2,45/101)$
are the diagonal entries of $D_0$. We use only $\rho_1>\rho_2>\rho_3>\rho_1^2>0$,
invertibility of the two linear parts and the fact that
all coordinates of $b$ and $v=D_1\ve_1$ are nonzero.
These are open conditions in the indicated coordinates.
For any constants $a_i$, the estimate
\[
   \sum_{i=1}^3 a_i\rho_i^n=O(\rho_1^{2n})
\]
forces $a_1=a_2=a_3=0$, by dividing successively by
$\rho_i^n$ and passing to the limit.

Suppose $\partial_1(g\circ f_u)(0)=0$ for every finite
word $u$. For any fixed $u$ put $G=g\circ f_u$.
Apply this assumption at $u0^n1$ and use the $C^2$
bound for $G$ near zero. We get
\begin{equation}\label{testderiv}
  0=DG(D_0^n b)D_0^n v
   =\sum_i \partial_iG(0)v_i\rho_i^n+O(\rho_1^{2n}).
\end{equation}
Hence $DG(0)=0$. Since $f_u$ has invertible linear part,
$Dg(f_u0)=0$. Next, if any smooth scalar function $h$
vanishes at all $f_u0$, put $H=h\circ f_u$. Now
\[
  0=H(D_0^n b)-H(0)
   =\sum_i \partial_iH(0)b_i\rho_i^n+O(\rho_1^{2n}),
\]
so $Dh(f_u0)=0$ for every $u$ as well. Applying this
observation inductively to each partial derivative of $g$
shows that all positive-order derivatives of $g$ vanish at
zero. This contradicts analyticity and nonconstancy on the
connected domain. Thus some $g\circ f_u$ has nonzero first
derivative in the first coordinate at zero. Further
composition on the right by $f_0^k$ for large $k$ gives the
cone condition on $Q$, since $D_0^k Q$ shrinks to
zero and $(\rho_i/\rho_1)^k\to 0$ for $i=2,3$.
For this test alone one could equally
assume smoothness and nonflatness at zero.

\subsection{Compactness and the boundary}
For the given $h$ it suffices initially to take words
of large length, so that $f_w Q$ lies in its domain.
This holds uniformly since $0\in K$. We claim that
after subtracting constants and dividing by positive
numbers the functions $h\circ f_w$ belong to a compact
family in $C^1(Q)$ consisting entirely of nonconstant
functions analytic on neighbourhoods of $Q$.

Here are details preventing degeneration to a constant.
At each point of $K$ some positive-order derivative of
$h$ is nonzero. By compactness, at every point some
derivative of order between one and $l$ has magnitude
at least $a>0$, with fixed $l,a$. Let $\sigma>0$ be
the smaller of the least singular values of $D_0,D_1$.
For $|w|=n$, the Taylor polynomial of $h\circ f_w$ at zero
has some coefficient of positive degree at most $l$
of modulus at least $a'\sigma^{ln}$ with $a'>0$.
Indeed apply the inverse linear map of $f_w$ to each
argument of the corresponding derivative tensor.
Fix $N\ge l$ with $0.601^{N+1}<\sigma^l$. Through
degree $N$ the Taylor error is $O(0.601^{(N+1)n})$
in $C^1(Q)$ by the chain rule and Taylor's theorem on
a compact neighbourhood of $K$. Subtract the constant
and divide by the largest absolute nonconstant coefficient
through degree $N$. Every limit along lengths tending to
infinity is then a nonconstant polynomial, as required.
For polynomials of bounded degree one can use the compact
family with zero constant and largest absolute coefficient
one from the outset, simultaneously for all the polynomials
and all words.

The strict cone condition for a fixed appended word is
open in this family. The derivative argument and compactness
give a common $N_0$ such that from each sufficiently long
word $w$ one may append at most $N_0$ letters to reach a
cone function. In particular every member of the family
has positive oscillation on $K$ and on both first-level
cylinders, by the same argument applied after each first
letter. Denote $\operatorname{diam}h(f_wK)$ by $\Delta_w$.
There is a common $\rho\in(0,1)$ with
$\Delta_{wi}\ge \rho\Delta_w$ for both children, by
continuity of the oscillations and compactness.
The finitely many shorter words are included by reducing
$\rho$, since they contain deeper cylinders.

There are also $N_1$ and $\tau>0$ such that for every $w$
there is an extension by $N_1$ letters whose entire image
has distance at least $\tau\Delta_w$ from the complement
of $h(f_wK)$. Indeed append a cone word followed by
$01$. The endpoint interval giving the margin varies
continuously for that fixed choice of words, so the
relative lower bound persists on an open neighbourhood
in the compact family. Use a finite subcover, include
the finitely many short words and extend arbitrarily
to a common length. The interval used in each case has
length at least $2\tau\Delta_w$.

For (a), along a coding of $y$ take the first prefix
with $\Delta_w\le r$. Then $\Delta_w\ge\rho r$ and
its image lies in the required window. For (b), at
each successive block of $N_1$ letters the conditional
chance of choosing the indicated extension is at least
$\gamma=\min(p,1-p)^{N_1}$. A success before the end
of $k$ blocks gives distance at least
$\tau\rho^{kN_1}\Delta$ from $\partial Y$, while failure
through $k$ blocks has probability at most $(1-\gamma)^k$.
Choosing the largest $k$ with $\tau\rho^{kN_1}>\eps$
gives the required power bound for small $\eps$.
This argument also shows that almost every sequence
has a prefix giving a cone function.

\subsection{From lines to nonlinear readings}\label{transfer}

We include details of the passage from linear projections
because the good direction depends on the prefix. We
will need only that every nonzero linear functional of
$\mu$ has exact dimension one. This follows from
\cite[Theorem~1.1]{BKK} since strong separation implies
exponential separation, the probability is fully
supported, the Lyapunov dimension is one by
\eqref{criticalprob}, and both proper exterior powers have
the properties checked next. In particular $\mu$ is nonatomic.

\paragraph{Checking the two exterior powers.}
In the bases $1,2,3$ and $12,13,23$ respectively the first
generator has strictly decreasing positive diagonal entries.
Its powers, divided by their largest diagonal entries,
converge to a rank-one map. The second generator in either
basis has no zero entry. For the second exterior power these
entries are the $2$-by-$2$ minors of $D_1$. The principal
minors are positive. Each remaining minor, up to sign, is a
positive diagonal entry of $D_0$ times an off-diagonal entry
of $D_1-D_0$, by the rank-one formula.
These properties persist for nearby pairs in the indicated
eigenbasis.

To see strong irreducibility, consider a finite union of
proper linear subspaces, forward invariant under both
generators in either of the two representations. If it
contains a nonzero vector $x$, infinitely many of its
iterates under the diagonal generator belong to one common
subspace. That subspace then contains each coordinate
component of $x$. Indeed, divide by the largest diagonal
entry to the relevant powers, pass to the limit, subtract
the corresponding component and repeat. In particular the
union contains a coordinate vector. Its image under the
second generator has three nonzero coordinates. Applying
the same argument to this image gives a subspace containing
all three coordinate vectors, a contradiction. Thus the
linear hypotheses of \cite[Theorem~1.1]{BKK} hold directly.

Fix a cone function $g$. We show that $\nu=g_*\mu$
has lower local dimension at least one almost everywhere.
Write $L_w$ for the linear part of $f_w$ and stop a word
the first time $\|L_w\|\le2^{-n}$. Then
\[
              \sigma 2^{-n}\le\|L_w\|\le 2^{-n}.
\]
By the two cone estimates for the first coordinate
in Section~\ref{switch}, $(L_w)_{11}\ge c_0\|L_w\|$
with $c_0>0$ independent of $w$. Estimate the derivative
against $L_w\ve_1$ using the cone condition and the
positive minimum of $|\partial_1 g|$ on $Q$.
Thus the functions
\[
        2^n\big(g(f_w x)-g(f_w0)\big)\qquad(x\in Q)
\]
differ uniformly by $o(1)$ from linear forms with norms
bounded above and bounded away from zero. This uses
uniform continuity of the gradient.

Let $\mathcal D_l$ be the dyadic partition of the line
at mesh $2^{-l}$, and write $\nu_w=(g\circ f_w)_*\mu$.
Fix $\eps>0$ and any large integer $N$. There is a
finite $M$ such that at every sufficiently late stop
$w$ of level $n$ one can choose $N\le m\le M$ with
\begin{equation}\label{localentropy}
                H(\nu_w,\mathcal D_{n+m})\ge (1-\eps)m .
\end{equation}
Otherwise take a sequence with $n$ and the failed upper
endpoint both going to infinity, and pass to a converging
subsequence of the linear forms. The rescaled laws after
centering converge to a compactly supported linear
projection of dimension one. It has no atoms, so its
fixed-mesh entropies are limits of those of the centered
laws. Its dyadic entropy divided by the level tends to
one, by Fatou's lemma for the lower bound using local
dimensions, and by bounded support for the upper bound.
Removing the centering can lose at most one bit at
any fixed mesh, by the overlap of two translated grids.
Choosing a single sufficiently large $m\ge N$ for this
limit gives a contradiction.

Here is a probability comparison which allows the scale
increment $m$ to depend on $w$. Use closed balls on the
line. All $g(f_wK)$ have diameter at most $C2^{-n}$,
say $C\ge1$. Choose an integer $R>4C+10$. Start at a
large level $n$ and a stopped prefix $w$. Pick $m=m(w,n)$
as in \eqref{localentropy} and continue until the stop
$w'$ of level $n+m$. Take $N$ large enough to ensure
strict extension. The conditional law of the output
given the current prefix is $\nu_w$, because the
choice was made from the letters so far.

Put $t=2^{-n-m}$ and $E=g(f_w K)$. Let $E^+$ be its
closed $2^{-n}$ neighbourhood. For each interval $J$
of length $t$ in $\mathcal D_{n+m}$ meeting $E$, put
\[
         q_J=\nu(J^+)/\nu(E^+),
\]
where $J^+$ is its closed $(R+2C+2)t$ neighbourhood.
These sets are inside $E^+$ for large $N$ and have
bounded overlap, so $\sum_J q_J\le C_1$ uniformly.
For $x'=g(f_{w'}0)$ use
\[
   Q_{w'}=\max\left\{2^{-2m},
               \frac{\nu(B(x',(R+C)t))}{\nu(E^+)}\right\}.
\]
It belongs to $[2^{-2m},1]$. If the actual output
$y$ belongs to $J$, then $|x'-y|\le Ct$, giving
$Q_{w'}\le q_J+2^{-2m}$ and
\begin{equation}\label{bill}
         \log\frac{\nu(B(y,R2^{-n}))}{\nu(B(y,Rt))}
                                       \ge -\log Q_{w'} .
\end{equation}
Indeed the first ball contains $E^+$ and the second
is contained in the ball about $x'$ in the definition.
There are $O(2^m)$ possible $J$, so the numbers
$q_J+2^{-2m}$ have bounded sum. Comparing them after
normalization with the probabilities $\nu_w(J)$ by
nonnegativity of relative entropy gives
\[
           \E[-\log Q_{w'}\mid w]
                           \ge (1-\eps)m-C_2 ,
\]
where $C_2$ is independent of $N,M,n$ and the prefix.

Iterate at the selected levels. The scores are measurable
at the next prefix and bounded by $2M$, so their
differences from the conditional means sum to $o(k)$
almost surely in $k$ blocks by the martingale strong
law (or by summing the differences divided by their
indices in $L^2$ and using Kronecker's lemma). The left
sides of \eqref{bill} telescope. As the increments are
between $N$ and $M$, monotonicity of ball masses gives
lower local dimension at least $1-\eps-C_2/N$ at all
scales. Let $\eps$ decrease to zero and $N$ tend to
infinity along a countable sequence. The upper local
dimension is at most one almost everywhere for any
finite measure on the line. This proves the claim.

By the previous subsection almost every sequence
eventually reaches a cone function $h\circ f_w$.
On the countably many first such cylinders the conditional
image laws are therefore exact dimensional of dimension
one. So is their mixture, by differentiation of finite
measures on the line: for each component, its mass
relative to the total mass of a shrinking ball tends
to a finite positive limit almost everywhere for that
component.

\subsection{Returning from squared distances}
Apply the polynomial statements to $x\mapsto\|x-z\|^2$.
The square root preserves local dimensions off zero,
and zero has no mass. The null-set conclusion for
distances follows directly from the Lipschitz bound.
For the uniform estimates, if distances on a cylinder
range between $m_0$ and $M_0$, an interval of length
at least $a(M_0^2-m_0^2)$ in the square has preimage
of length at least $a(M_0-m_0)/2$. The same factor
$a/2$ transfers the lower ratio of child to parent
diameters, using the parent's $M_0$ for both.
The first-prefix argument proves (a). For (b), the
boundary on the nonnegative line, including zero
when present, goes to the corresponding boundary
under squaring. Distance at most $\eps(M_0-m_0)$
from the boundary of the whole distance set becomes
distance at most $2\eps(M_0^2-m_0^2)$ from the
boundary of its square, using the extreme values on
the whole set. This proves Theorem~\ref{anyreading}.

\subsection{A four-word test for distances}\label{four}

There is a much shorter check of interval existence for
distances alone. It even works on every cylinder.
Pull squared distance back by any cylinder map
$x\mapsto W x+w$. The result is
\[
           g(x)=x^{\mathsf T}M x-2u^{\mathsf T}x+\text{constant},
              \qquad M=W^{\mathsf T}W ,
\]
where $M$ has nonnegative entries and positive diagonal.
We include the empty word. Set
$\rho=(3/5,1/2,45/101)$, the diagonal of $D_0$, and
$v=D_1\ve_1$. Test the first derivative at zero for
$g$ and for $g\circ f_0^n f_1$, $n=0,1,2$.
If the first test vanishes then $u_1=0$. Half the
remaining derivatives are
\[
  q_n=\sum_{i,j} v_i M_{ij}(\rho_i\rho_j)^n
                          -\sum_{i=2,3}u_i v_i\rho_i^n .
\]
The combination $q_2-(\rho_2+\rho_3)q_1+\rho_2\rho_3 q_0$
is strictly positive. The second sum cancels, and
$\rho_i\rho_j\le\rho_1^2<\rho_3$ makes every factor
$(\rho_i\rho_j-\rho_2)(\rho_i\rho_j-\rho_3)$ positive.
Some derivative is therefore nonzero. Appending enough
zeros gives the cone condition, hence an interval, and
taking square roots preserves nondegeneracy. This proof
does not use any dimension theorem.

\section{Stability under perturbations}\label{open}

No arithmetic identities of the two matrices are needed
for the Cantor set conclusion. We record an open version,
including parameters at which distinct monomials in
the eigenvalues coincide.

\begin{thm}\label{stable}
For every pair of affine maps in some open neighbourhood
of \eqref{twoletters} there is a unique $p_0\in(0,1/3)$
for which the Bernoulli entropy equals minus the top
Lyapunov exponent. For this probability all the conclusions
of Theorem~\ref{anyreading} hold for the perturbed system.
In the two quantitative conclusions the constants for
polynomials of each fixed bounded degree and for all
centres can be taken uniform over a common neighbourhood.
\end{thm}

\begin{proof}
Use the first fixed point as origin and a continuously
chosen real eigenbasis for the first linear part, close
to the original basis. Use the same symbols $D_0,D_1,b$
for the perturbed data in these coordinates. Write
$\rho_1>\rho_2>\rho_3>0$ for the diagonal entries of
$D_0$. We still have $\rho_1^2<\rho_3$ and all six
ratios $\rho_i/\rho_j$, $i\ne j$, are distinct.
The estimates for the first-coordinate cones, strict
contraction, the invariant ball and strict ordering of
the endpoints persist. Separation also persists. For
example the attractor varies continuously in Hausdorff
distance by uniform contraction of the coding maps.
The critical probability can be located by monotonicity.
At our original pair every entry of $D_1-D_0$ is strictly
positive. This remains true in the moving eigenbasis,
and both matrices have nonnegative entries. Replacing
any $0$ by a $1$ can only increase a product entrywise.
Couple the Bernoulli choices by common uniform random
variables. It follows that the top exponent is
nondecreasing in $p$, by taking the limit for the
logarithm of the maximum row sum.

The exponent depends continuously on the maps and on $p$.
Indeed the logarithm of the first diagonal entry of a
product differs from the sum for two consecutive
subproducts by a uniformly bounded amount, using both
cones. This entry is uniformly comparable to the norm.
Comparing multiples of a fixed length with the limit
therefore bounds the error of the expected log norm
divided by that length by a constant times its reciprocal.
In particular, after shrinking the neighbourhood, minus
the exponent lies between $0.7$ and $0.8$ for all
$0\le p\le 1/3$. Since $H$ increases strictly there and
$H(1/8)<0.7<0.8<H(1/3)$, the critical probability
exists, is unique in this range and exceeds $1/8$.

\subsection{The affine orbit}
We show that the Zariski closure of the affine semigroup
contains all translations and the determinant-one linear
group. Use the homogeneous matrix representation. The
closure is a group as before. It contains the flow
$(D_0^t,0)$ for every real $t$, since every polynomial
along this curve is a linear combination of exponentials
with positive bases and vanishing at positive integers
forces vanishing identically.

Write $L=\diag(\ln \rho_i)$ and $C=D_1 L D_1^{-1}$.
Conjugating the flow by $f_1$ gives tangent vector
$(C,-Cb)$ at the identity. All off-diagonal entries of
$C$ are nonzero in a neighbourhood of our pair. Indeed,
at the given matrices, put $A=\diag(a_i)$,
$B=A+\eta x y^{\mathsf T}$ as in \eqref{example},
and $l_i=\ln\rho_i$. For $i\ne j$,
\[
  C_{ij}=\frac{\eta x_i y_j}{a_j}
     \left(l_j-l_i-
       \frac{\eta\sum_k x_k y_k (l_k-l_i)/a_k}
            {1+\eta\sum_k x_k y_k/a_k}\right).
\]
The first difference has modulus greater than $0.1$
and the correction less than $10^{-4}$. Also $Cb\ne0$
by invertibility.

Under conjugation by powers of $f_0$ the off-diagonal
entries have multipliers $\rho_i/\rho_j$, and the
translation coordinates have multipliers $\rho_i$.
All are distinct and different from one, since the
smallest ratio is larger than $\rho_1$. Vandermonde
inversion gives each off-diagonal matrix unit and at
least one nonzero pure translation as tangent vectors.
Here one can take linear combinations of tangents by
multiplying curves and changing their time parameters.
For a curve through the identity with tangent $U$, its
value at $t/n$ raised to power $n$ tends to $\exp(tU)$,
still in the closure. The corresponding shears generate
$\SL_3$, which moves the one translation direction to
all others. This proves the claim. In particular the
normalized linear semigroup is Zariski dense in $\SL_3$:
its group closure contains the linear commutators, since
scalar factors cancel. By polynomial continuation it
contains the commutators of $\SL_3$, which generate
that group.

\subsection{Analytic readings at resonant parameters}
The affine orbit statement gives more than is needed for
the interval argument. In the moving eigenbasis,
$\rho_1>\rho_2>\rho_3>\rho_1^2>0$ still holds and
all coordinates of $b$ and $D_1\ve_1$ remain nonzero.
The test in \eqref{testderiv} therefore applies verbatim,
including when products of different powers of the
eigenvalues agree. The two exterior-power checks also
persist. Thus the rest of the proof in
Section~\ref{dust} goes through.

For uniformity at
any fixed degree, take a closed parameter ball inside the
neighbourhood where the arguments hold. Cross it with
the compact family of normalized polynomials used above.
The cone tests and interval margins are open conditions
for each fixed word. The oscillations on the attractors
vary continuously. The same finite subcover argument
on this product supplies uniform constants.

In fact, for every invertible affine map $T$ of $\R^3$
the same constants work for $h(Tx)$, uniformly in $T$,
in both quantitative assertions. Indeed a nonconstant
polynomial stays nonconstant and its degree is unchanged.
The normalizations used above remove arbitrary changes of
scalar and constant term. For distances, $x\mapsto
\|Tx-z\|^2$ is such a polynomial of degree two. The
square-root estimate depends only on the relative interval
and boundary estimates for this polynomial. No bound on
the condition number of $T$ is needed. For qualitative
dimension and gauge conclusions one may also fix $T$
and apply the corresponding reading result.

\end{proof}

\subsection{How much smoothness is needed?}

Analyticity played two roles. We needed a nonzero jet
along the attractor, and we used a derivative test for
the limiting polynomials. The latter argument can be
used unchanged when only the limits are analytic.

\begin{cor}\label{jet}
Consider the original system or a sufficiently small
perturbation as in Theorem~\ref{stable}.
Let $1\le l\le m$ be integers and $0<\alpha\le1$ with
\[
                       0.601^{m+\alpha}<0.445^l .
\]
Suppose $h$ is real valued and $C^{m,\alpha}$ near $K$
and at each point of $K$ has some nonzero derivative
of order between one and $l$. Then the conclusions of
Theorem~\ref{anyreading} for the individual reading $h$
hold. In particular they hold for any $C^{1,3/5}$
function with nowhere vanishing gradient on $K$, or
for any smooth function with a nonconstant Taylor
series at every point of $K$.
\end{cor}

\begin{proof}
In the chosen coordinates both linear parts have norm
below $0.601$ and least singular value above $0.445$.
These strict inequalities follow at the original pair
from $\|D_1-D_0\|<10^{-4}$, and persist. In the smooth
case compactness first supplies a finite $l$, and we
can take $m$ large. In the gradient case use
$601^8<445^5\cdot 1000^3$.

As in Section~\ref{dust}, normalize the pullbacks by
words of length $n$ using their Taylor polynomials,
now of degree $m$. The normalizing factor is bounded
below by a constant times $0.445^{ln}$, using compactness
and the jet hypothesis. Before normalization the
$C^1(Q)$ error is $O(0.601^{(m+\alpha)n})$.
For the gradient, the remainder of order $m-1+\alpha$
acquires one further factor from the linear part of
the word. Thus all limits along lengths tending to
infinity are nonconstant polynomials.

In particular we only need the open cone tests around
this compact set of polynomial limits. Finitely many
such neighbourhoods cover it and contain all sufficiently
long normalized pullbacks, since every sequence with
lengths tending to infinity has a convergent subsequence.
The same applies to the strict interval margins and to
the lower bounds for the oscillations on both children.
Thus the block argument of Section~\ref{dust} applies,
including the finitely many shorter words by extension.
The proof in Section~\ref{transfer} for a cone function
uses only a continuous gradient. Finally $h$ is Lipschitz
on $K$, giving the same null-set conclusion.
\end{proof}


\clearpage
\begin{thebibliography}{99}
\raggedright
\bibitem{Aoun}
R. Aoun.
The central limit theorem for eigenvalues.
\arX{1902.09202}.

\bibitem{BKK}
B. B\'ar\'any, A. K\"aenm\"aki and I. Kolossv\'ary.
Projections of self-affine sets onto lines.
\arX{2607.14740}.

\bibitem{BM}
P. G. Barrientos and D. Malicet.
Limit theorems for random matrix products with a simple top
Lyapunov exponent.
\arX{2610.12678}.

\bibitem{BQ}
Y. Benoist and J.-F. Quint.
Central limit theorem for linear groups.
\arX{1603.09086}.

\bibitem{BH}
I. Bhouri and Y. Heurteaux.
Measures and the law of the iterated logarithm.
\arX{1004.1501}.

\bibitem{BS}
E. Breuillard and C. Sert.
The joint spectrum.
\arX{1809.02404}.

\bibitem{Cuny}
C. Cuny.
A compact LIL for martingales in $2$-smooth Banach spaces with applications.
Bernoulli 21 (2015), 374--400.
\arX{1209.3680}.

\bibitem{EK}
U. Einmahl and J. Kuelbs.
Cluster sets for partial sums and partial sum processes.
\arX{1403.6971}.

\bibitem{Forghani}
B. Forghani.
Asymptotic entropy of transformed random walks.
Ergodic Theory Dynam. Systems 37 (2017), 1480--1491.
\arX{1410.0457}.

\bibitem{LL}
F. Ledrappier and P. Lessa.
Exact dimension of Furstenberg measures.
\arX{2105.11712}.

\bibitem{Lessa}
P. Lessa.
Entropy and dimension of disintegrations of stationary measures.
\arX{1908.01754}.

\bibitem{MS}
I. D. Morris and C. Sert.
A converse statement to Hutchinson's theorem and a dimension gap
for self-affine measures.
\arX{1909.08532}.

\bibitem{Peneau}
A. P\'eneau.
Limit theorems for a strongly irreducible product of independent
random matrices under optimal moment assumptions.
\arX{2408.11474}.

\bibitem{PV}
V. Protasov and A. Voynov.
Matrix semigroups with constant spectral radius.
\arX{1407.6568}.

\bibitem{RS}
M. K. Roychowdhury and K. Simon.
Quantization dimension for self-similar measures of overlapping construction.
\arX{2208.11749}.

\bibitem{Stout}
W. F. Stout.
The Hartman--Wintner law of the iterated logarithm for martingales.
Ann. Math. Statist. 41 (1970), 2158--2160.
\stout.

\bibitem{Tamuz}
O. Tamuz.
\href{https://www.tamuz.caltech.edu/teaching/ma140b/lectures.pdf}{Lecture notes on random walks}.
California Institute of Technology, 2022.

\bibitem{XGL}
H. Xiao, I. Grama and Q. Liu.
Berry--Esseen bound and precise moderate deviations for
products of random matrices.
J. Eur. Math. Soc. 24 (2022), 2691--2750.
\href{https://doi.org/10.4171/JEMS/1142}{doi:10.4171/JEMS/1142}.

\bibitem{Zhang}
Y. Zhang.
Stopping rules and the Poisson boundary of random walks on countable groups.
\arX{2610.39345}.
\end{thebibliography}
\end{document}